\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathcal A}
\newcommand{\M}{\mathcal M}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\newcommand{\G}{\mathcal G}
\newcommand{\h}{\mathfrak h}
\newcommand{\g}{\mathfrak g}
\newcommand{\sa}{\mathrm{sa}}

\newcommand{\der}{\mathrm{der}}
\newcommand{\CH}{\operatorname{CH}}

\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\SL}{\operatorname{SL}}

\newcommand{\SO}{\operatorname{SO}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\End}{\operatorname{End}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\rank}{\operatorname{rank}}

\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\Qb}{\overline{\Q}}
\newcommand{\Fp}{\overline{\F}_p}
\title{Higher Prym monodromy and integral Tate classes\\on unramified covers}
\author{Christopher D. Long}
\date{31 December 2026}
\hypersetup{pdftitle={Higher Prym monodromy and integral Tate classes on unramified covers},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
Let $X$ be a generic curve on any component of the $p$-rank $f$ stratum in characteristic $p$, with genus $g\ge3$ and $2\le f\le g$. For every geometrically connected finite étale Galois cover $Y\to X$ with a $p$-group as deck group, the connected geometric monodromy on $H^1(Y)$ is the derived centralizer of the deck group in the symplectic group. For a finite list of such covers one finite extension suffices for the integral Tate conjecture on all products of the curves and their Jacobians, in all codimensions and at every $\ell\ne p$. We construct absolutely simple ordinary Pryms over global function fields for which the first Tate classes outside the divisor algebra occur in arbitrarily high codimension, even with the endomorphism field fixed. In characteristic zero we obtain full connected monodromy for covers extending over a handlebody without requiring a redundant generator. At very general points the integral Hodge classes are algebraic away from the deck order. In the ordinary and complex cases we also compute integral strong coniveau under a restriction on the deck representations. The proof uses changes of graph at a rational nodal curve in the ordinary case, two motions of a nodal curve at lower $p$-rank, and an integral calculation with determinant cycles and exterior powers.
\end{abstract}

\section{Introduction}

Fix a prime $p$. By a generic curve of $p$-rank $f$ we mean a smooth projective geometrically connected curve whose moduli point over $\Fp$ is the generic point of an irreducible component of the reduced $p$-rank $f$ locus in $\M_g$. Here $f$ is the dimension of $H^1_{\et}(X_{\overline K},\F_p)$ over $\F_p$. The field $K$ will be finitely generated over $\F_p$. Throughout, a connected cover means a \emph{geometrically connected} cover. We form connected composita over the geometric base, choosing compatible lifts of a base point. Before using a Galois action we allow a finite extension of the field of definition for the cover and deck action. The connected monodromy group is unchanged by this choice.

Let $Y\to X$ be a connected finite \'etale Galois cover with group $G$. In a characteristic-zero coefficient field put
\begin{equation}\label{eq:central}
 V=H^1(Y),\qquad
 \G_G(V)=\left(\big(\Sp(V)^G\big)^\circ\right)^{\der}.
\end{equation}
Here we use geometric \'etale cohomology over $\Q_\ell$ for $\ell\ne p$, or Betti cohomology over $\Q$ for complex curves. The superscript $G$ denotes the centralizer, and the alternating form is cup product. Our monodromy assertion is simultaneous on all the multiplicity spaces.

\begin{theorem}\label{thm:main}
Suppose $g\ge3$, $2\le f\le g$, and $X/K$ is generic of $p$-rank $f$. For every connected finite \'etale Galois cover $Y\to X$ with $G$ a $p$-group, the identity component of the Zariski closure of $\Gal(\overline K/K\Fp)$ on $V$ is $\G_G(V)$ for all $\ell\ne p$. Moreover
\[
 \End^0_{\overline K}(\Jac Y)=\Q[G].
\]
Take any finite list of such covers of the same $X$, allowing intermediate curves. There is one finite extension $L/K$ such that for every finite extension $L'/L$, every product $Z$ of the curves and their Jacobians with arbitrary repetitions, every $i$ and every $\ell\ne p$, the map
\begin{equation}\label{eq:integral}
 \CH^i(Z_{L'})\otimes\Z_\ell
 \longrightarrow H^{2i}_{\et}(Z_{\overline K},\Z_\ell(i))^{\Gal(\overline K/L')}
\end{equation}
is surjective. In particular every integral class with finite orbit is algebraic over $\overline K$. With $\Q_\ell$ coefficients surjectivity holds over each field of definition finitely generated over $\F_p$.
\end{theorem}

There is no bound on the order, exponent or nilpotency class of the groups. In particular one may take any finite portion of a tower of connected \'etale cyclic covers of degree $p$ starting at $X$. The Galois closure at each step still has $p$-power degree, by taking composita of the conjugate covers at the preceding step. The finite extension in Theorem~\ref{thm:main} may depend on the chosen covers. Even the existence of a degree-one zero-cycle can depend on the field.

The first classes outside the divisor algebra can occur in arbitrarily high codimension on a single absolutely simple variety. In Theorem~\ref{thm:simple} we start from one curve and construct many pairwise nonisogenous Pryms with this property. For instance a suitable ordinary genus-three curve in characteristic three gives $360$ such varieties of dimension $12$, each with a two-dimensional space of middle Tate classes modulo products of divisors. We also obtain examples of unbounded dimension with the same imaginary quadratic endomorphism field.

There is also a topological version. Write $\Sigma_g$ for a closed oriented surface with base point. A handlebody of genus $g$ has fundamental group $F_g$, free of rank $g$. Identifying its boundary with $\Sigma_g$ gives a quotient $\varphi:\pi_1(\Sigma_g)\to F_g$ killing a system of meridians.

\begin{theorem}\label{thm:handle}
Let $g\ge3$ and let $\pi_1(\Sigma_g)\twoheadrightarrow G$ be any finite quotient factoring through $\varphi$. On first cohomology of the covering surface the identity component of the Zariski closure of the image of the stabilizer of the epimorphism in the pointed mapping class group is $\G_G(V)$.

On a very general complex curve with this topological cover, the rational Hodge conjecture holds on every product of intermediate curves and their Jacobians. The cokernel of the integral Hodge cycle map in every degree has order divisible only by primes dividing $|G|$. One may use several quotients of the same $\varphi$ by taking their joint image.
\end{theorem}

The group here is the full stabilizer in the mapping class group. The subgroup of classes extending over the handlebody preserves a Lagrangian. The subgroup cut out by determinant one on each multiplicity has finite index and is Zariski dense in the indicated group. The whole image may be disconnected in Zariski closure. For example, for $g=3$ and a cyclic quotient of order three, pushing the base point around a loop mapping to a generator fixes the epimorphism and acts on covering cohomology by that deck generator up to inversion. On a nontrivial character multiplicity the dimension is four and the determinant is nontrivial. A common factorization matters when taking a joint image.

\begin{theorem}\label{thm:more}
The following additional conclusions hold.
\begin{enumerate}
\item In Theorem~\ref{thm:main} one can use any finite $G$ on a component admitting the split degeneration of Section~\ref{sec:boundary}. For the integral assertion take $\ell\nmid |G|$ as well as $\ell\ne p$. Use this hypothesis on one common Galois cover for products.
\item For a single cover in either theorem, suppose no complex irreducible representation of $G$ is of symplectic type. Then the generalized Hodge conjecture holds in Theorem~\ref{thm:handle}. When $f=g$ the Frobenius form of the generalized Tate conjecture holds in Theorem~\ref{thm:main}, with the same extension to split degenerations. We give the filtration in Section~\ref{sec:level}. The filtration result holds integrally away from the deck order and ground characteristic, including equality with strong coniveau. The hypothesis is automatic for odd-order groups.
\item For prescribed $g,f$ as in Theorem~\ref{thm:main} and any bound $b$, the monodromy and cycle conclusions for all $p$-group covers of order at most $b$ hold also for a Zariski dense set of moduli points of transcendence degree one on each component. There is also a number field result and a lifting statement, given in Section~\ref{sec:global}.
\end{enumerate}
\end{theorem}

\subsection{Earlier work and the method}

For abelian deck groups in characteristic zero see Looijenga~\cite{loo}. Bader \cite[Theorems 2.1 and 2.2]{bader} computes cyclic Prym images for the handlebody group and its twist subgroup. Looijenga's later arithmeticity theorem \cite[Theorem 1.1]{loo2} applies to covers trivial over a genus-two subsurface with connected boundary. Grunewald, Larsen, Lubotzky and Malestein \cite[Theorem 1.6]{gllm} prove arithmeticity on individual factors for $\varphi$-redundant epimorphisms, where the map from the free group kills a member of a free basis. On these redundant components cm\_symmetry\_scout and lelong\_ridge \cite[Section 5]{brauerh} prove joint connected monodromy. Landesman, Litt and Sawin \cite[Theorem 1.3]{lls} prove full connected monodromy for arbitrary unramified covers for $g\ge2r+2$, where $r$ is the largest irreducible degree of $G$. Neither restriction is used here for the handlebody case. For example one can take $g=3$ and the product of a two-generator nonabelian finite $p$-group with a nontrivial cyclic $p$-group. This requires three generators.

For handlebody quotients the absence of nonzero finite orbits in rational homology already follows from Boggi, Putman and Salter \cite[Theorems A and B]{bps}. The lifts of the meridians span a Lagrangian, since the lifted disk system cuts the covering handlebody into balls. Thus the symplectic span of lifts of simple closed curves is the full space. We make no claim about all surface quotients in small genus. The genus-three counterexample of Fu to the Putman--Wieland conjecture \cite[Theorem 1.1 and (2.2)]{fu} uses a Heisenberg quotient with elementary abelian quotient of rank six. That epimorphism cannot factor through $F_3$.

For the moduli of curves in characteristic $p$ we use the boundary results of Achter and Pries \cite[Section 3 and Theorem 4.5]{ap}, who also determine the monodromy of the base curves in the range considered here. In the nonordinary case we use the generic $a$-number and the nodal smoothness result of \cite{strata}. At a curve with $f$ nonseparating nodes we move one of the points defining a node. At a second curve in the same boundary we move a component of positive genus through the nodes of a rational curve. These two motions together give every equivariant map needed in the unipotent part of the stabilizer of the graph cohomology.

In the ordinary case the normalization at the chosen degeneration is rational. A different argument uses the logarithms of inertia at nodes. We change the dual graph by expanding a vertex and contracting a different edge. We show that the symmetric operators obtained from these changes generate the full space of self-adjoint operators commuting with the deck group under addition and $A,B\mapsto AB+BA$. The genus-three case requires a separate argument even when the associative algebra is known.

For the cyclic determinant cycles see Schoen \cite[Sections 1--2]{schoen}, Patel and Zhang \cite[Theorems 1.1--1.2]{pz} and OpenAI \cite[Lemma 3.4]{gale}. OpenAI \cite[Theorem 1.1]{gale} proves rational Hodge for powers at Hodge-generic points of the full abelian-cover variation, allowing a CM factor. The Brauer induction argument for complex finite-cover determinants is due to cm\_symmetry\_scout and lelong\_ridge \cite[Theorems A and B and Corollary C]{brauerh}. They obtain rational Hodge on redundant components and in the large-genus range of \cite{lls}. We use their strategy. We treat unramified covers in arbitrary characteristic and control the determinant lattices. Using the symmetric power before passing to ordered factors is important when the coefficient prime divides the factorial of a multiplicity. For the underlying invariant theory on exterior powers see De Concini and Procesi \cite{dcp}.

Hazama \cite{haz} treats generalized Hodge for stably nondegenerate abelian varieties. For Lefschetz subrepresentations in the totally real case see Vial \cite[Theorem 3.7]{vial}. Abdulali \cite[Theorem 5.1]{abd} gives the implication from ordinary Hodge on powers to generalized Hodge for abelian varieties of PEL type with semisimple Hodge group subject to a condition on type III factors. This already gives the rational generalized Hodge implication for our complex Jacobians in Theorem~\ref{thm:support}. Indeed our Hodge group is the derived Lefschetz group, and the representation hypothesis excludes definite quaternionic factors. Our argument specifies source powers and gives the integral filtration. Ercan \cite[Theorems A--C and Section 9]{ercan} studies uniform denominators in powers and strong coniveau. We use the theta divided powers of Jacobians. The corresponding minimal classes can fail to be algebraic on very general principally polarized abelian varieties of dimension at least four \cite[Theorem 1.1]{eng}.

For rational Tate on abelian fourfolds over finitely generated fields see Broe and Jiang \cite[Theorem 1.1]{broe}, and for abelian varieties over finite fields see Milne \cite[Theorem 3.1]{milne}. Our proof for the unramified covers uses neither the Hodge conjecture for CM abelian varieties nor the Tate conjecture for arbitrary abelian varieties over finite fields.

\section{The centralizer and determinant cycles}\label{sec:det}

For a finite group $G$ we let it act on a curve on the left and on cohomology by inverse pullback. Work first over a splitting field of characteristic zero. For an irreducible representation $R$ put
\begin{equation}\label{eq:mult}
 W_R=\Hom_G(R,V),\qquad V=\bigoplus_R R\otimes W_R.
\end{equation}
If the cover is unramified, then
\begin{equation}\label{eq:cw}
 \dim W_R=(2g-2)\dim R+2\,{\bf1}_{R=1}.
\end{equation}
Indeed a nonidentity deck transformation has no fixed points. Its trace on $V$ is two by the fixed point formula, and the genus upstairs is $1+|G|(g-1)$. This also follows from the cellular complex in characteristic zero.

Cup product pairs opposite types. The derived group in \eqref{eq:central} is a product, with one $\SL(W_R)$ for each pair $R,R^\vee$ of distinct types. It acts on the opposite multiplicity by the dual. A self-dual $R$ with symmetric form gives $\Sp(W_R)$, and one with alternating form gives $\SO(W_R)$. In the latter case $\dim W_R\ge8$ for $g\ge3$. These descriptions follow by taking the commuting endomorphisms in \eqref{eq:mult} and imposing the pairing. For $g\ge3$ the commutant of $\G_G(V)$ is the image of the group algebra, which acts faithfully by \eqref{eq:cw}. In particular the two standard actions in a dual pair are inequivalent since their dimension is at least four.

We give the determinant argument with integral coefficients when possible. Fix a prime $\ell$ different from the ground characteristic and prime to $|G|$. Use the integers $O$ in a finite unramified extension of $\Q_\ell$ large enough to split $G$ and all its subgroups, including on the residue field. In the Betti case tensor the integral lattice with $O$. One may take the extension containing the $|G|$-th roots of unity. The integral group algebra is a product of matrix algebras over $O$. Indeed the split semisimple reduction has matrix units, and one may lift a complete system of orthogonal diagonal idempotents over the complete local ring. The intervening blocks are free of the ranks given by reduction. Within one factor, mutually inverse identifications of the column ideals lift by inverting their composites, units in the rank-one corners. This gives matrix units. The lifted irreducible lattices and their multiplicities give \eqref{eq:mult} over $O$. Each paired block is unimodular. On a self-dual irreducible a generator of the invariant form line is perfect by reduction, and has the indicated symmetry by extension of scalars. These arguments include $\ell=2$ when $|G|$ is odd. An odd-order group has no self-dual complex irreducible besides the trivial one, since squaring permutes its elements and the Frobenius--Schur indicator of every nontrivial irreducible is zero.

By an algebraic class over $O$ we mean an $O$-linear combination of classes of integral cycles, with the Tate twist for its codimension understood. The arguments with $O$ also apply over a splitting field of characteristic zero with all denominators allowed, including for $\ell\mid |G|$. We work over an algebraically closed ground field in the construction.

\subsection{The cyclic calculation}

\begin{lemma}\label{lem:cyclic}
Let $q:C\to B$ be a connected finite \'etale cyclic cover of order $m$ with group $A$, and put $h=g(B)$. For a nontrivial character $\chi$ and $n=2h-2$, the line $\bigwedge^n H^1(C)_\chi$ in $H^n(\Jac C)$ has an algebraic generator over $O$ when $\ell\nmid m$. This includes the case in which the ground characteristic divides $m$.
\end{lemma}

\begin{proof}
The case $n=0$ uses the unit class. Assume $h\ge2$. Take the finite quotients
\begin{equation}\label{eq:quot}
 C^n \xrightarrow{\ b\ } C^{(n)}\xrightarrow{\ d\ } Z
 \xrightarrow{\ a\ } S=B^{(n)},\qquad
 Z=C^n/\big(\ker(A^n\to A)\rtimes S_n\big)
\end{equation}
where the arrow on groups is multiplication. Superscript $(n)$ denotes the symmetric power. The map $a$ is an $A$-torsor. Indeed the stabilizer of any geometric tuple in $A^n\rtimes S_n$ has trivial product in $A$, by following the displacements around each permutation cycle and using freeness on $C$. Hence the residual action is free. A free action of the finite constant group gives an \'etale torsor, also in residue characteristics dividing its order. Thus $Z$ is smooth since $S$ is smooth.

Consider the canonical linear system $P=|\omega_B|\simeq\PP^{h-1}$ in $S$. As in Schoen's calculation \cite[Section 2]{schoen}, its normal bundle has top Chern number $(-1)^{h-1}$. To see this, on $B\times P$ the universal divisor $D$ has bundle $\omega_B\boxtimes\OO(1)$. Push forward
\[
 0\longrightarrow\OO\longrightarrow\OO(D)
 \longrightarrow\OO_D(D)\longrightarrow0
\]
to $P$. The third term gives $T_S|_P$ by the tangent description of effective divisors. The image of the preceding term is $T_P$ by the Euler sequence. Thus the normal bundle is the kernel in
\[
 0\longrightarrow N_{P/S}\longrightarrow H^1(B,\OO)\otimes\OO_P
 \longrightarrow H^1(B,\omega_B)\otimes\OO_P(1)\longrightarrow0,
\]
which gives the claim. The torsor splits over $P$. Its $m$ disjoint lifts have the same self-intersection number. For one lift $P_0$ let $u_\chi$ be the projection of $[P_0]$ to $\chi$ by the character idempotent. It follows that
\begin{equation}\label{eq:gram}
 \int_Z u_\chi u_{\chi^{-1}}=(-1)^{h-1}/m .
\end{equation}

Put $Q=db$. In $H^n(C^n)$, $Q^*u_\chi$ belongs to $H^1(C)_\chi^{\otimes n}$ since the nontrivial character on each factor excludes degrees zero and two. Permutations act with the Koszul sign. Hence $Q^*u_\chi$ is an alternating tensor. The lattice of alternating tensors in top degree is generated by the signed sum on an ordered basis, without division by $n!$. Such generators for $\chi$ and $\chi^{-1}$ pair to $n!$ times a unit by perfect duality. On the other hand $\deg Q=m^{n-1}n!$. From \eqref{eq:gram} the two pullbacks pair to
\begin{equation}\label{eq:cancel}
 (-1)^{h-1}m^{n-2}n!.
\end{equation}
Both pullbacks are integral, so both are primitive. The cancellation takes place in characteristic zero and makes no invertibility assumption on $n!$.

For the exterior class take the Abel map $j:C^{(n)}\to J=\Jac C$ with an origin chosen, and put $b_\chi=j_*d^*u_\chi$. This class has degree $2\dim J-n$. For $w\in H^n(J)$ we have
\begin{equation}\label{eq:abel}
 n!\int_J b_\chi w=\int_{C^n} Q^*u_\chi\,(jb)^*w .
\end{equation}
Under $H^n(J)=\bigwedge^n H^1(C)$ the component of $(jb)^*w$ in degree one on every factor is the alternating tensor of $w$. This follows by expanding the sum on $H^1$. The other terms do not pair with $Q^*u_\chi$. Hence $b_\chi$ is a primitive functional on the opposite top exterior line and zero on all other direct summands. Applying the polarization identification with degree $n$ gives the result. We verify its integral algebraicity next.
\end{proof}

\subsection{Exterior powers on Jacobians}

\begin{lemma}\label{lem:fourier}
On products of Jacobians with their product principal polarizations the exterior duality
\[
 H^{2d-i}(J)\longleftrightarrow H^i(J),\qquad d=\dim J ,
\]
defined by Poincar\'e duality and the polarization on $H^1$, is algebraic over $O$ in both directions, with the required twists. So are the projectors onto each degree, and the maps on $\bigwedge^i H^1$ induced by $O$-linear combinations of homomorphisms on $H^1$ coming from abelian homomorphisms.
\end{lemma}

\begin{proof}
Here are the details of integral Fourier duality used in the proof. Compare \cite[Theorem 1.1 and pp.~13--14]{fourier}. For a theta class $\theta$ on a Jacobian of dimension $d$, $\theta^j/j!$ is the class of the Abel image of the $(d-j)$-th symmetric power by the Poincar\'e formula \cite[p.~14]{fourier}. The classical complex formula also gives the \'etale one by lifting the pointed smooth curve and specializing the Abel pushforward. Smooth pointed curves lift by unobstructedness and algebraization, and the Abel maps in these degrees are generically of degree one onto their images. The latter follows by imposing independent conditions on differentials at successive general points. Over a product use the multinomial expansion. Consequently for the Poincar\'e divisor
\[
 B=m_J^*\theta-\operatorname{pr}_1^*\theta-\operatorname{pr}_2^*\theta
\]
all $B^j/j!$ are integral algebraic, where $m_J$ is addition. The same holds for any $O$-linear combination of pullbacks of such divisors. All divided expressions here are computed in the fraction field and shown to lie in the given lattice.

The class $B$ lies in bidegree $(1,1)$ for the two factors. Under the polarization it is the perfect alternating tensor on $H^1$. The expansion of $B^i/i!$ in bidegree $(i,i)$ is the matrix of all $i$-minors of this tensor up to the common sign $(-1)^{i(i-1)/2}$. As a correspondence it acts only from degree $2d-i$ and gives the claimed duality there. The version with $2d-i$ in place of $i$ gives its inverse up to sign, by the complementary minor identity in a symplectic basis. This also gives the degree projectors by composition. For a map $T:H^1(J)\to H^1(J')$ as in the statement, take the corresponding sum of pullbacks on the second factor of $B$ to $J\times J'$. Its divided $i$-th power gives the matrix of minors with $T$ applied in the second factor. Precompose with inverse duality to obtain $\bigwedge^i T$. This works for nonintegral field coefficients in the rational argument as well.
\end{proof}

In particular tensor compositions involving partial exterior coproducts are available integrally. The coproduct is induced by the sum of the inclusions into different copies of a lattice in $H^1$, followed by projection to the prescribed multidegree. It sends a basis wedge to the sum over ordered partitions of the basis with the usual exterior signs.

\begin{proposition}\label{prop:volume}
For every $R$ in \eqref{eq:mult}, choose a copy of $W_R$ inside $H^1(Y)$ by a minimal diagonal matrix unit of $O[G]$. Its top exterior power has a primitive algebraic generator on $\Jac Y$. In particular the determinant is trivial on connected geometric monodromy, and in the Betti case on the Hodge group.
\end{proposition}

\begin{proof}
For a subgroup $S\subset G$ and a linear character $\chi$ of $S$ consider
\[
 W(\chi)=\Hom_S(\chi,V)=\Hom_G(\operatorname{Ind}_S^G\chi,V).
\]
The character projector realizes this as a summand of $V$. Pullback identifies it integrally with the corresponding character piece for the cyclic cover $Y/\ker\chi\to Y/S$, since the order of $\ker\chi$ is a unit and the norm gives the inverse up to this order. Lemma~\ref{lem:cyclic} supplies its primitive volume. A trivial character uses the point class on the quotient Jacobian. Pullback and norm on curves are realized on Jacobians, so these identifications are algebraic. The dual summand $W(\chi^{-1})$ pairs perfectly with $W(\chi)$.

Brauer induction \cite[Chapter 10]{serre} gives an identity
\begin{equation}\label{eq:brauer}
 R\oplus\bigoplus_\alpha\operatorname{Ind}_{S_\alpha}^G\chi_\alpha
 \simeq \bigoplus_\beta\operatorname{Ind}_{S_\beta}^G\chi_\beta
\end{equation}
over the fraction field, with each character linear. It holds on the indicated $O$-lattices since the split matrix blocks have matching ranks. Pass to multiplicity spaces. In the first cohomology of a sufficiently large power of $\Jac Y$, placing each summand in a separate factor, we have an isomorphism
\[
 \bigoplus_\beta W(\chi_\beta)\longrightarrow
 W_R\oplus\bigoplus_\alpha W(\chi_\alpha)
\]
induced by a matrix over $O[G]$. Indeed in the block $R'\otimes W_{R'}$ each summand selects a direct summand on the $R'$ index, and the ranks on the two sides agree by \eqref{eq:brauer}. Choose an isomorphism on these index lattices and extend by zero on complements. Matrices of deck transformations realize every such choice. This argument also accounts for possible Schur indices before coefficient extension.

The exterior product of the primitive generators on the left maps by Lemma~\ref{lem:fourier} to a primitive volume on the right. To cancel a summand on the right take the generator for its opposite character, apply the inverse polarization duality on that Jacobian, cup and integrate in that factor. This gives a unit by perfect exterior pairing. Repeating proves the assertion for $W_R$. In particular we have used no factorial in the cancellation of induced summands. Connected geometric monodromy fixes the classes, since they are algebraic over a finite extension in the arithmetic setting and are constructed in families after finite choices. In characteristic zero one can also use normality of connected monodromy in the derived generic Mumford--Tate group \cite[Theorem 1]{andre}. The Hodge group fixes the volume classes by algebraicity.
\end{proof}

\section{Specialization on the moduli space}\label{sec:boundary}

We use an anchor, a freely moving smooth marked point on the base curve with a chosen lift to the cover. This removes automorphisms of the cover over the identity of the base. The generic anchor also avoids the fixed points of all nonidentity automorphisms of the smooth base. One may adjoin it by the regular extension $K(X)/K$. Work over algebraically closed constants. All constructions on the pointed stable moduli stack can be read on \'etale charts. One can retain additional free markings, in particular to distinguish vertices and edges. Configuration spaces of these markings on smooth curves are geometrically irreducible. Extra choices of finitely many labels, or extensions of the field of definition of a geometric generic point, do not affect the connected images considered here. More explicitly, for a finitely generated extension of function fields the image on restricting an absolute Galois representation has finite index in its original image, by taking the relative separable algebraic closure. One can apply this over algebraically closed constants. On the automorphism-free locus the stack is an algebraic space and contains a dense scheme open. On a normal integral parameter the generic Galois image on a lisse sheaf is the full fundamental group image, since connected finite \'etale covers remain connected at the generic point.

\subsection{The boundary used in the proof}

Take an irreducible component of the $p$-rank $f$ stratum, and its closure in the stable pointed space. On nodal curves the rank is the sum of the ranks of the smooth normalization components and the first Betti number of the graph, by the normalization sequence. Use the smooth locus of the reduced exact-rank stratum belonging to our component. For $f=g$ this is the ordinary open in the stable moduli space. In characteristic zero use the whole stable space, with the convention $f=g$ for the boundary construction.

Put $t=g-f$. The pointed nodal curve we use is described by
\begin{equation}\label{eq:bouquet}
 D\ \text{of genus }t,\qquad f\ \text{ordered pairs of distinct points on }D
 \ \text{identified}.
\end{equation}
All $2f$ points and the anchor are mutually distinct. For $t=0$ take a projective line. For $t>0$ take $D$ smooth of rank zero with $a$-number one, where the $a$-number is the dimension of the Cartier kernel on regular differentials. A \emph{split degeneration} means an \'etale cover at \eqref{eq:bouquet} trivial on the normalization, in the same connected component of the based cover parameter over this smooth locus as the smooth generic cover. This condition concerns a specified component. For arbitrary $G$ the parameter need only be \'etale near the objects used below.

\begin{lemma}\label{lem:extend}
Each component in Theorem~\ref{thm:main} admits the boundary \eqref{eq:bouquet}. For a $p$-group every cover in that theorem has a split degeneration. For any finite group, every generating $f$-tuple gives a split degeneration on some cover component above the chosen base component.
\end{lemma}

\begin{proof}
For $t>0$ use Achter and Pries \cite[Lemmas 3.2 and 3.3]{ap} successively, retaining the preimages of the previous nodes as free markings. At each step a nonseparating node lowers genus and rank by one on the normalization. This places the general pointed curve in \eqref{eq:bouquet}, with $D$ in a rank-zero component, in the closure in question. Take the generic $a$-number there by \cite[Theorem 1]{strata}, or a supersingular elliptic curve when $t=1$. The nodal smoothness assertion \cite[Corollary 14]{strata} applies because there is just one nonordinary vertex, of $a$-number one. The same is true after introducing the rational components used below. All these curves are stable on forgetting the anchor, so the pointed version follows by smooth pullback. In particular the reduced rank stratum is smooth at these points and transverse to the node parameters. For $t=0$ this follows from ordinary openness and the usual deformation of stable curves \cite{dm}.

For clarity, the sheaf of based finite $G$-torsors on a proper family of such curves is represented \'etale locally on the parameter by the space of its local sections, with stalks the based torsors on the geometric fibres. Over a strictly henselian local base use proper \'etale lifting \cite[Tag 0A48]{stacks}. Passing from the separably closed residue field to its algebraic closure leaves finite \'etale covers unchanged by topological invariance. One may then extend algebraically closed fields \cite[Tags 0BQN and 0A49]{stacks}. A based isomorphism is unique, so local objects descend, and finite presentation gives the description over \'etale neighborhoods. More explicitly, take the disjoint union of charts with sections and identify them on the open equality loci in their fibre products. This gives an \'etale algebraic space on any base chart. For an arbitrary test family, compare a given cover with a lift of its fibre over the strict henselization at each point of the test base. The same lifting equivalence makes them uniquely isomorphic there, hence locally on the test base. This verifies the asserted parameter property after base change. Connected fibres define an open by semicontinuity of $h^0(\OO)$. One may always work on connected finite-type opens containing the finitely many test images. A connected component of the resulting smooth parameter is irreducible and dominates the base component. The generic image on smooth curves therefore applies to this parameter.

For a $p$-group the based parameter is finite \'etale on the indicated rank locus. On each geometric fibre $C$ the Artin--Schreier sequence gives
\begin{equation}\label{eq:AS}
 \dim_{\F_p} H^1_{\et}(C,\F_p)=f,\qquad H^2_{\et}(C,\F_p)=0.
\end{equation}
Indeed Frobenius minus the identity on $H^1(C,\OO_C)$ is surjective, by the nilpotent and bijective decomposition over an algebraically closed field. Induct along central extensions with kernel $\F_p$. Each quotient torsor lifts since its obstruction lies in the zero group of \eqref{eq:AS}. Choose a point over the given anchor lift. In terms of homomorphisms of the based fundamental group the lifts then differ by arbitrary homomorphisms to the central kernel. Thus the number of based torsors is $|G|^f$, allowing disconnected torsors here.

Lift the entire list at a geometric point to the strict henselization and spread it to an \'etale neighborhood. The list stays pairwise distinct under generization and each image subgroup stays the same by surjectivity of the specialization map on geometric fundamental groups \cite[Tag 0C0P]{stacks}. The family is flat and proper with geometrically connected reduced fibres. In particular the open equality loci of the sections are also stable under specialization, hence closed on a noetherian chart. Shrinking gives pairwise disjoint sections. By the constant count these exhaust all fibres. Connectedness is constant on each section locally by the same specialization argument, or by testing the composites with all nonzero homomorphisms to $\F_p$. This proves finite \'etaleness also for the connected covers.

Consequently each connected component of the based parameter for connected $p$-group covers surjects onto the smooth rank component. At \eqref{eq:bouquet} the cover splits on $D$ by rank zero and the same maximal subgroup property. For any finite $G$ a split cover at this curve is described by a generating tuple $h_1,\ldots,h_f$. There is one copy $D_u$ per $u\in G$, and the $i$-th gluing goes from sheet $u$ to sheet $u h_i$. This describes a connected finite \'etale cover even at the nodes, and the preceding parameter argument gives a smooth generic cover on its component.
\end{proof}

\subsection{A common cohomology space}

Over the connected normal parameter just described consider the family of covering curves. Let $j$ be the inclusion of its dense smooth-curve open. Through the boundary calculations we use the full geometric fundamental group image of this open in the based stack component. The individual elements we construct need not survive restriction to a given finite level cover of the parameter. We use invariance under finite-index restriction only for the Lie algebra and identity component. Use $\Lambda=\Z/\ell^a$ and denote by $\HH$ the proper direct image in degree one with these coefficients. At a geometric boundary point write $K_0$ for the first cohomology of the special fibre, $E$ for the cohomology in degree one of its dual graph and $M$ for that of its normalization. We use the same letters after passage to $\Q_\ell$.

\begin{lemma}\label{lem:path}
Cospecialization identifies $K_0$ with a subspace of $V$ fitting into
\begin{equation}\label{eq:flag}
 0\longrightarrow E\longrightarrow K_0\longrightarrow M\longrightarrow0,
 \qquad K_0=E^\perp,\qquad V/K_0=E^\vee
\end{equation}
over geometric constants, with a Tate generator chosen. Transport along a chain of connected test families on which $\HH$ is lisse at every level can be realized on these subspaces by elements of full geometric monodromy, in any fixed endpoint cospecializations.
\end{lemma}

\begin{proof}
Cospecialization is injective at each finite level \cite[Tag 0C0P]{stacks}. Normalization gives the exact sequence in \eqref{eq:flag} with free terms. Cup product on the special fibre followed by trace on the general fibre is the sum of the products on the normalized components. Indeed each component point class can be represented at a smooth point lifting locally to a section. This makes $E$ the radical of the restricted form, and the genus formula gives \eqref{eq:flag}.

For any tuple length $b$, let $Q$ be the finite set of geometric monodromy orbits of $b$-tuples in the generic fibre of $\HH$. The orbit map on the open extends by adjunction to a map of sheaves of sets
\[
 \HH^{\,b}\longrightarrow j_*\underline Q=\underline Q .
\]
The equality follows because strict local rings of the normal parameter are integral and the smooth open is dense. Thus the orbit label of every tuple is preserved by the indicated transports, even on a singular test curve. Choose a compatible integral basis of the special cohomology at one endpoint. At each level a single generic monodromy element realizes the prescribed transport of this basis. The sets of choices are nonempty nested closed subsets of the compact $\ell$-adic image of the \'etale fundamental group, also over $\C$. Their intersection proves the assertion.
\end{proof}

Write $\h$ for the Lie algebra of connected geometric monodromy. It is reductive. In positive characteristic use semisimplicity of arithmetic $H^1$ over a finitely generated field \cite[Section 1]{zarhin} and normality of the geometric image. In characteristic zero use semisimplicity of the polarizable variation over a smooth parameter \cite[Corollary 4.2.9]{delss} and comparison. A finite smooth level or further markings may be used in this assertion about connected groups. The trace form of $V$ on $\h$ is nondegenerate. In fact on a maximal torus it is the Gram form of integral weights spanning the rational character space. The radical is an ideal, so nondegeneracy on the Cartan subalgebra suffices.

\section{Two motions when the normalization has positive genus}\label{sec:motions}

Assume $t>0$ in \eqref{eq:bouquet}. The covering graph $\Gamma$ has vertices $G$ and edges $u\to u h_i$, one for each $u\in G$ and $1\le i\le f$. With $U=\Q_\ell[G]$ the regular module we have
\begin{equation}\label{eq:graph}
 0\longrightarrow\Q_\ell\longrightarrow U\longrightarrow U^f
 \xrightarrow{\ (\pi_i)\ } E\longrightarrow0,\qquad
 M=U\otimes H^1(D).
\end{equation}
Thus every type occurs in both $E$ and $M$, since $f\ge2$.

\begin{proposition}\label{prop:motion}
The elements of $\h$ lowering the filtration $0\subset E\subset K_0\subset V$ induce all $G$-equivariant maps $M\to E$.
\end{proposition}

\begin{proof}
First move only the outgoing point of pair $i$ on $D$, avoiding all other marks. Keep the labels on the split copies and fix the anchor. Normalization gives a lisse extension of the constant $M$ by the constant $E$, at every finite coefficient level. Indeed the exact sequence is relative and an extension of free locally constant modules is locally constant by lifting a basis locally. A loop induces a shear from $M$ to $E$ of the form
\begin{equation}\label{eq:shear}
 e_u\otimes w\longmapsto\lambda(w)\pi_i(e_u).
\end{equation}
Here $e_u$ is the $u$-th basis vector and $\lambda$ evaluates a first cohomology class on the loop, up to a common sign. To verify the formula represent a class on each copy by a $\Lambda$-torsor. Gluing means identifying the two fibres of these torsors on each edge, up to translations at vertices. Moving the outgoing point evaluates the torsor on the loop at precisely that edge. Passing to edge cochains modulo vertex coboundaries gives \eqref{eq:shear}. The punctured curve surjects on the fundamental group of $D$, so the evaluations span $H^1(D)^\vee$ after taking $\ell$-adic coefficients.

Lemma~\ref{lem:path} lifts these shears to geometric monodromy. The lifts are trivial on all three graded pieces, the last by symplecticity. They are unipotent, so their logarithms belong to $\h$ and retain the given block.

Next let all $2f$ points and the anchor come together at one smooth point of $D$ with distinct first-order velocities. Blowing up gives a rational component carrying the points. Identify the pairs on it. The limit consists of $D$ attached to a rational $f$-nodal curve $A$ carrying the anchor. Above it the cover $A'\to A$ has graph $\Gamma$, and copies of $D$ attach at the preimages of the attachment. Along this collision $E$ and $M$ keep their constant identifications. Indeed partial normalization at the persistent $f$ pairs leaves one copy of $D$ per sheet with a rational tail in the limit. Pullback by contraction identifies their first cohomologies. Thus $K_0$ stays lisse without a choice of splitting.

For the second motion let the attachment of $D$ move around the $k$-th loop of $A$. Here is the construction through the node. On the rational normalization bring the attachment to the outgoing point of loop $k$ and blow up their collision. Upstairs each edge $u\to u h_k$ is subdivided at a rational vertex $b_u$, and $D_u$ attaches at $b_u$ by a separating edge. The same limiting pointed cover is obtained by approaching the incoming point, with the copy of $D$ there labelled $u h_k$. Identify the main rational sheets by the identity and the outgoing $b_u,D_u$ with the incoming $b'_{u h_k},D'_{u h_k}$. Use the identity on the fixed pointed curve $D$. The three-pointed rational components identify uniquely by the two main-sheet branches and the attachment. The identification is left $G$-equivariant and preserves the anchor, including when $h_k=1$. Contracting the first segment puts the attachment at $u$ and contracting the second puts it at $u h_k$. The two segments give the same oriented coedge in graph cohomology because the edge to $D_u$ is separating. In both families partial normalization at the persistent edges and contraction of rational trees identify the two graded pieces, with the indicated labels. The anchor stays on the main rational vertex. Return between the smooth attachment positions through the connected open of the rational normalization with the fixed split sheets. Thus the combined transport acts trivially on $E$ and by right translation by $h_k$ on the first factor of $M$.

All these test families stay on the smooth ambient rank component by Lemma~\ref{lem:extend}. Apply Lemma~\ref{lem:path} and return to the original frame. Conjugation by the full group preserves $\h$. On \eqref{eq:shear} it precomposes by every right translation, independently of off-diagonal terms in the lifts. A $G$-map $U\to E$ is determined by its value at $e_1$, and the $\pi_i(e_u)$ span $E$. This proves the proposition.
\end{proof}

\begin{lemma}\label{lem:negative}
The conclusion of Proposition~\ref{prop:motion} implies $\h=\Lie\G_G(V)$.
\end{lemma}

\begin{proof}
Choose a $G$-equivariant symplectic splitting in \eqref{eq:flag} with weights $-1,0,1$ on $E,M,E^\vee$. Filter endomorphisms by degree at most $i$ for this grading. In $\g=\Lie\G_G(V)$ the degree $-1$ space is $\Hom_G(M,E)$ with the other block prescribed by adjunction. Brackets of these elements span degree $-2$. Indeed in a non-self-dual pair the two adjacent rectangular blocks on one multiplicity space are independent. Their products span the entire extreme rectangle. On a self-dual type the bracket contracts the two middle vectors by their perfect pairing and produces the symmetric or alternating product of the outer vectors. Every middle multiplicity is positive by \eqref{eq:graph}. This proves the claim in the whole product at once. Since there is no lower degree the brackets are pure operators in $\h$. Subtraction gives the full pure degree $-1$ as well.

By Proposition~\ref{prop:volume}, $\h\subseteq\g$. Nondegeneracy of trace on $\h$ gives the full degree $2$ in its associated graded, by pairing against degree $-2$. Prescribing the functional to vanish on degree $-2$ forces the degree $2$ block to vanish, so we also get the full degree $1$ by pairing against degree $-1$.

The two signs of degree one generate $\g$. For $\SL$ use elementary matrices in adjacent blocks. In the isometry cases bracket an outer vector times a middle vector with a dual outer vector times a second middle vector. The result on the outer block is the corresponding matrix unit times the middle pairing. On the middle block it is the elementary infinitesimal isometry of the two middle vectors times the outer pairing, up to sign. With outer pairing one, take the same middle vector twice for an alternating middle form, or distinct orthogonal basis vectors for a symmetric middle form. This spans the middle isometry algebra alone. Subtract these terms to obtain all outer matrix units. Thus the associated graded has full dimension, proving equality. We have made no assumption that $\h$ is graded.
\end{proof}

\section{Changing the graph in the ordinary case}\label{sec:slides}

Now $f=g$ and $D$ is rational. We also work in characteristic zero in this section. In \eqref{eq:flag} the graph cohomology $E$ is a Lagrangian and $M=0$. We will use maps $E^\vee\to E$ as symmetric tensors on $E$. In a $G$-equivariant symplectic splitting $V=E\oplus E^\vee$ write $n(A)$ for the infinitesimal endomorphism with just the upper right block $A$.

\subsection{The graph operators}

For a graph with rational components and an oriented edge write its \emph{coedge} for the class of the corresponding edge cochain modulo vertex coboundaries. Use the rational vector spaces in the graph description, extending coefficients as necessary. In the graph of \eqref{eq:bouquet} put $U=\Q^G$, with left regular action, and write
\begin{equation}\label{eq:FG}
 H_i x(u)=x(u h_i),\qquad
 E=U^g/\delta U,\qquad
 \delta x=((1-H_i)x)_i,\qquad
 F_i:U\to E,\quad G_i=F_i H_i.
\end{equation}
Here $F_i$ is the $i$-th coordinate map and $G_i$ indexes the same coedges by their terminal vertices. Indeed $H_i e_u=e_{u h_i^{-1}}$. Use the standard dot product on $U$ and let $L^t$ denote transpose to its dual for a map $L$ from $U$. The tensor $LL^t$ denotes $\sum_u L(e_u)\otimes L(e_u)$.

\begin{lemma}\label{lem:slides}
The Lie algebra $\h$ contains $n(LL^t)$ for all rational linear combinations $L$ of the $2g$ maps $F_i,G_i$. It contains these operators also for the maps after any sequence of the following changes, always transported into the original $E$. One may permute or reverse the oriented edges and, for $i\ne k$, replace $h_i$ by $h_k^{-1}h_i$ with the remaining labels unchanged. The latter change gives
\begin{equation}\label{eq:slide}
 F'_i=F_iH_k,\quad G'_i=G_i,\qquad
 F'_k=F_k+F_i,\quad G'_k=(F_k+F_i)H_k
\end{equation}
with the other maps unchanged.
\end{lemma}

\begin{proof}
For a simultaneous smoothing of the base nodes with positive thicknesses $a_b$ the monodromy pairing for curves gives the inertia logarithm, up to a common sign and choice of Tate generator,
\begin{equation}\label{eq:mon}
 n\left(\sum_b a_b\sum_{e\mid b}\epsilon_e\otimes\epsilon_e\right),
\end{equation}
where $\epsilon_e$ is the coedge upstairs. See \cite[Expos\'e IX, (9.2.2)--(9.2.9), (12.3.7), (12.4.1)--(12.4.4) and (12.10.1)]{sga}. In this formula the character lattice of the torus of the generalized Jacobian is graph homology. Its dual in cohomology is the graph summand, by gluing line bundles or the Kummer sequence. A node with equation $xy=z^{a_b}$ over a trait of uniformizer $z$ has thickness $a_b$, unchanged at all its lifts by \'etaleness. In characteristic zero one can equivalently use the twists along the disjoint vanishing circles.

The independent smoothing parameters are available on the stable pointed space and the based parameter is \'etale there. First take all thicknesses one, then increase just one to two. The resulting operators belong to $\h$ since inertia is unipotent. In making the subtraction one can choose paths into the smooth parameter and match the graph embeddings by Lemma~\ref{lem:path}. The action on the quotient is then forced by the pairing. Thus the tensor for one edge orbit belongs to the upper block in this fixed frame.

Collide two distinct half-edges on the rational normalization, leaving the anchor on the main component. The new rational component carries these two points and the attachment node. The covering graph has an extra vertex $b_u$ attached to each old vertex $v_u$. Its attachment coedge equals the sum of selected outgoing coedges minus the sum of selected incoming coedges, by incidence at $b_u$. Contracting all the attachment edges identifies the graph cohomology with the original one. This realizes the signed pair sum in \eqref{eq:mon}, including when the two half-edges are ends of the same loop. Polarization with the individual squares now gives the assertion for all $L$.

To check the transport, partial normalization at all the persistent nodes leaves labelled rational trees specializing from rational curves. Hence the first cohomology stays lisse, and pullback of persistent edge cochains is precisely the identification under the contraction. Lemma~\ref{lem:path} transports pure upper operators by the tensor square of this identification. This does not require a preserved choice of complement to $E$.

For the stated change of generators collide the outgoing ends of $i$ and $k$. The three relevant edge families in the expanded graph are
\[
 v_u\longrightarrow b_u,\qquad
 b_u\longrightarrow v_{u h_k},\qquad
 b_u\longrightarrow v_{u h_i}.
\]
Contracting the first family gives the old graph. Contracting the second gives a new graph with $b_u$ now on sheet $u h_k$. Both families are matchings, and both contractions arise from the preceding collision construction. In the second description one collides the outgoing $i$ and incoming $k$. Thus the new $i$-edge with source $w$ is the old third edge with index $w h_k^{-1}$, and the new $k$-edge is the first edge, whose coedge is the sum of the old $i,k$ coedges. This proves \eqref{eq:slide}. All moves take place on the same component, and repeating them gives the assertion.
\end{proof}

\subsection{The symmetric operators generated by the graph}

Equip $E_\R$ with the fixed positive definite metric inverse to $N=\sum_i F_i F_i^t$, using the original graph. The tensor $N$ is positive definite on the dual since the coordinate maps together are onto. Use $*$ for adjoint in the fixed metrics. Let $J$ be the real vector space generated by all $LL^*$ of Lemma~\ref{lem:slides}, closed under $A,B\mapsto AB+BA$. In particular $I\in J$. The transported maps need not preserve the metric. They give the tensors in that lemma before we use $N$ to turn them into endomorphisms.

\begin{proposition}\label{prop:jordan}
For every finite group $G$ and every generating $g$-tuple with $g\ge3$,
\[
 J=\End_G(E_\R)^{\sa},
\]
the entire space of equivariant self-adjoint operators.
\end{proposition}

\begin{proof}
We first determine the commutant. Suppress scalar extensions from the notation. For two independent vectors $c,c'\in\R^g$ of coordinate sum zero the maps $\sum c_i F_i,\sum c'_i F_i$ are jointly injective from $U\oplus U$. Indeed a relation gives
\[
 c_i u+c'_i w=(1-H_i)v \quad(1\le i\le g).
\]
Sum and take the inner product with $v$. Since $H_i$ are isometries this gives $\sum_i\|(1-H_i)v\|^2=0$. Independence gives $u=w=0$. This works in any transported presentation.

Suppose $B$ commutes with $J$. Then $B$ preserves $\im L=\im LL^*$ for every linear combination of the half-edge maps of one presentation. For injective $L$ write $BL=LA_L$. A general pair $L,L'$ is jointly injective by the preceding nonempty open condition, and comparison with $L+L'$ forces $A_L=A_{L'}$. Fixing one such $L$ gives equality for a dense open of $L'$, hence by linearity
\begin{equation}\label{eq:common}
 BL=LA \quad\text{for every such }L
\end{equation}
with a single $A\in\End_\R(U)$.

The kernels at distinct indices have zero intersection, for either choice of half-edge. In fact
\[
 \ker F_i=(1-H_i)U^{H_j,\ j\ne i},\qquad
 \ker G_i=(1-H_i^{-1})U^{H_j,\ j\ne i}.
\]
A vector $(1-H_i^{\pm1})v$ in one of the kernels at $j\ne i$ is orthogonal to $v$ since $H_j v=v$. Hence it is zero. Apply \eqref{eq:common} after \eqref{eq:slide}. The stationary maps $G_i$ and $F_j$, for $j$ different from $i,k$, force the new common operator to be $A$. The changed $F_i$ then gives $\im[A,H_k]\subset\ker F_i$. Varying $i\ne k$ proves $[A,H_k]=0$. Thus $A$ belongs to the left regular algebra and $B$ is the action of the same element on $E$. The converse is immediate. The associative envelope of $J$ is closed under adjoint, so the real double centralizer theorem gives
\begin{equation}\label{eq:env}
 \A=\langle J\rangle_{\rm assoc}=\End_G(E).
\end{equation}

We must recover the self-adjoint part from the smaller closure operation. Split $I$ into orthogonal minimal nonzero projections $p_i$ in $J$. Such a decomposition exists by spectral projections, which are polynomials in a self-adjoint operator. Compression $pXp$ belongs to $J$ for $p$ a projection in $J$, by applying the operation twice and subtracting $pX+Xp$. Hence diagonal corners are scalar on $p_iE$ by minimality. Compression to $p_i+p_j$ and subtraction of the diagonal terms give each symmetric off-diagonal pair separately.

Write $D_{ij}=p_i Jp_j$ for the space of single off-diagonal blocks. A nonzero $X\in D_{ij}$ is a scalar times an isometry onto $p_i E$ since squaring the pair shows that $XX^*$ and $X^*X$ are scalar. Multiplying pairs gives
\begin{equation}\label{eq:triangle}
 D_{ij}D_{jk}\subset D_{ik}\qquad (i,j,k\text{ distinct}).
\end{equation}
The nonzero corners therefore partition the indices into complete connected components. Compression by the sum $z$ of the projections in each component separates its contribution to $J$, and $z$ is central in $\A$.

For a component of size at least three, identify its spaces isometrically with the first by elements of the respective off-diagonal corners. All ordered corners then contain $I$ by \eqref{eq:triangle}. The same inclusions identify all these spaces with one common space $D$ closed under multiplication and adjoint. Its self-adjoint elements are scalar, by expanding $(X+I)^*(X+I)$ and subtracting $X^*X+I$. Thus the associative algebra on the component is a full matrix algebra over $D$ and $J$ contains all of its self-adjoint part.

Let $z$ now correspond to at most two indices. By \eqref{eq:env} and the commutant calculation it comes from a central self-adjoint idempotent of $\R[G]$, uniquely since $E$ contains $U$. Put $U_0=zU$, $E_0=zE$, $d=\dim_\R U_0$, $m=\dim_\R E_0$. By \eqref{eq:FG},
\begin{equation}\label{eq:ranks}
 m=(g-1)d+\dim U_0^G.
\end{equation}
A general $L$ restricts to an injection $U_0\to E_0$. This excludes one index since a scalar cannot have rank $0<d<m$. For two indices the two halves have equal dimensions and every element of $zJ$ has the form
\[
 T=\begin{pmatrix}aI&X\\X^*&bI\end{pmatrix},
 \qquad XX^*=X^*X=cI .
\]
It satisfies $T^2-(a+b)T+(ab-c)I=0$. A nonzero singular positive $T$ has just one nonzero eigenvalue and rank $m/2$, by taking its trace. Apply this to $LL^*$ on the component. We get $d=m/2$, so $g=3$ and $U_0^G=0$. For every presentation and every $L$ from it, $L^*L$ on $U_0$ is scalar. This is a single scalar on the whole summand, even if it contains several representation types.

Let $D=\End_G(U_0)$, generated by the restricted $H_i$ since it is the compression of the right regular algebra. Polarizing $L^*L$ for $F_i,G_i$ gives
\begin{equation}\label{eq:scalar}
 H_i+H_i^*\in\R I \quad\text{on }U_0
\end{equation}
whenever $F_i$ is nonzero there, since $F_i^*F_i$ is then a positive scalar. If $F_i=0$, the kernel formula forces $H_j=I$ on $U_0$ for $j\ne i$ and $1-H_i$ invertible. Replace $h_j$ by $h_i h_j$ by a slide and orientation changes. The unchanged $h_i$ now has nonzero coordinate map. Thus \eqref{eq:scalar} holds for every generator in every presentation. In particular it holds for the pair products $H_iH_j$ and triple product $H_1H_2H_3$ by successive slides.

Write $H_i=c_iI+Q_i$ with $Q_i^*=-Q_i$. The pair tests make $Q_i Q_j+Q_j Q_i$ scalar. An orthonormal basis $J_1,\ldots,J_r$ of their skew parts' real span for the normalized negative trace form therefore consists of anticommuting operators with square $-I$. The triple test makes
\[
 Q_1Q_2Q_3-Q_3Q_2Q_1
\]
scalar since all lower terms have scalar symmetric parts. This expression is alternating trilinear on their span since each vector in it has scalar square. If $r=3$ it follows that $2J_1J_2J_3$ is scalar, whence $J_3=\pm J_1J_2$. A basis of $D$ is thus $I$ for $r=0$, $I,J_1$ for $r=1$ and $I,J_1,J_2,J_1J_2$ otherwise. In the last case the four elements are orthonormal for the trace inner product $\Tr(X^*Y)/d$ by anticommutation. In each case $X^*X$ is the sum of squares of the coordinates times $I$. Thus $D$ is a division algebra and $U_0$ is irreducible over $\R$.

Finally $E_0\simeq U_0^2$ by joint injectivity and dimension. Put $s=\dim_\R D$. In some presentation the space of restrictions of the maps $L$ has dimension strictly greater than $s$. For $s=1$ use the jointly injective pair. Otherwise by slides arrange all three $H_i$ nonscalar, multiplying any scalar slot by a nonscalar one. Each $1-H_i$ is now invertible. A real relation among the six maps means precisely
\[
 \alpha_i I+\beta_i H_i=(1-H_i)A_0\quad(1\le i\le3),\qquad A_0\in D,
\]
by \eqref{eq:FG} and injectivity of $\delta$ on $U_0$. The allowable $A_0$ form the intersection of the three planes $\R I+\R H_i$, since these are subalgebras containing $(1-H_i)^{-1}$. It has dimension two for $s=2$, and one for $s=4$ since two generators then fail to commute. The span thus has dimension four or five respectively.

If the squares failed to span the self-adjoint commutant on $E_0$, choose a nonzero self-adjoint $G$-map $Z$ there orthogonal to them under trace. A nonzero-eigenvalue eigenspace contains a copy of $U_0$. The maps into this copy have dimension $s$ in the $2s$-dimensional $\Hom_G(U_0,E_0)$, so their intersection with the span of the $L$ contains a nonzero $L$. But then $\Tr(ZLL^*)=\lambda\Tr(LL^*)\ne0$ for that eigenvalue $\lambda$. This proves the assertion on the last remaining components.
\end{proof}

\subsection{Completion of the monodromy theorem}

\begin{proof}[Proof of the monodromy assertions]
For $t>0$ use Proposition~\ref{prop:motion} and Lemma~\ref{lem:negative}. For $t=0$ identify $E^\vee$ with $E$ by $N$. Let $J_-$ be the space of pure upper blocks in $\h$ and $J_+$ the space of lower left blocks of elements of $\h$. By Lemma~\ref{lem:slides} we have $I\in J_-$. For $Y_0\in\h$ with lower left block $C$,
\[
 [n(I),[n(I),Y_0]]=-2n(C).
\]
Thus $J_+\subseteq J_-$. The trace pairing on $\h$ gives the opposite dimension inequality by restriction to pure upper blocks. Take a lift in $\h$ of the lower block $I$. Bracketing it successively with $n(A),n(B)$ gives, up to sign, $n(AB+BA)$. Thus $J_-$ contains the entire space of equivariant self-adjoint blocks by Proposition~\ref{prop:jordan}. Indeed the generators, transport matrices and fixed metric are rational, so the assertion about their span under the indicated operations transfers by scalar extension from $\Q$ to $\R$ and $\Q_\ell$.

The bracket of $n(I)$ with the chosen lift has diagonal $(I,-I)$ and a pure upper correction, which can now be removed. Bracketing with the resulting diagonal separates the three degrees. Hence both pure off-diagonal spaces occur in full. On each dual pair the two opposite rectangles generate $\mathfrak{sl}$ by matrix units. On each isometry factor their brackets give the full middle block $\mathfrak{gl}$ since products of symmetric matrices span all matrices, as do products of skew matrices in size at least three. For the latter, products on pairs of indices sharing a third give the off-diagonal units and squares give pair sums of diagonal units. The skew case has size $(g-1)\dim R\ge4$. This proves equality by Proposition~\ref{prop:volume}.

In characteristic zero a handlebody epimorphism gives precisely such a split degeneration. Cut the surface along the meridians. The cover of the resulting punctured sphere is trivial since all boundary loops are killed. Pinching the seams gives \eqref{eq:bouquet}, with gluing labels the images of the free generators. Conversely smoothing this \'etale graph cover glues the sheets along those annuli and realizes the given epimorphism. The smooth pointed cover parameter corresponds by covering theory to the stabilizer of the based epimorphism, as in \cite[Section 1.1]{lls}. Comparison of topological and \'etale monodromy gives the assertion over $\Q$.

In positive characteristic the commutant computation following \eqref{eq:cw} proves the assertion about endomorphisms. Indeed every geometric endomorphism is defined after a finite extension and its action commutes with connected monodromy. The action of the endomorphism algebra tensored with $\Q_\ell$ is faithful, and the deck algebra already has the full dimension of the commutant.
\end{proof}

\section{Integral invariants in the exterior algebra}\label{sec:integral}

De Concini and Procesi \cite[Theorems 10.4, 11.1, 14.4, 15.1 and Corollary 14.5]{dcp} treat exterior invariants for the classical groups, including the integral divided powers of pairings. Compare also \cite[proof of Corollary 8.1]{ercan} for symplectic tensor matchings. We give a direct leading-term proof for the lattices we use, keeping track of the operations to be realized by cycles.

Return to the splitting ring $O$ of Section~\ref{sec:det}. By the invariant lattice we mean the intersection with the invariant space in characteristic zero. The group acts on a direct sum of standard lattices and, for linear groups, their duals. A divided power of a degree-two class $\beta$ means the element $\beta^{[a]}=\beta^a/a!$ in the exterior algebra over the fraction field.

\begin{proposition}\label{prop:int}
For the product of the groups in \eqref{eq:central}, all invariant lattices in tensor products of exterior powers of the standard and dual copies are spanned by the following operations.
\begin{enumerate}
\item For a symplectic group take products of divided powers of the pair tensors between copies and of the alternating bivector on each individual copy.
\item For a special linear group use products of volumes, their components under exterior coproduct and duality by the opposite volumes.
\item For a special orthogonal group, with $2$ invertible, use products of divided powers of pair tensors between copies and the duality given by the volume.
\end{enumerate}
The same assertion holds over splitting fields of characteristic zero.
\end{proposition}

\begin{proof}
Take each group separately since saturated submodules of free $O$-modules split over $O$. Write $V_0$ for the standard lattice of rank $d$ and $r$ for the number of copies. The tensor products are multidegrees in
\[
 \bigwedge(V_0\otimes O^r).
\]
We compare the characteristic-zero dimension with a lower bound for the rank of an explicit matrix over the residue field. A unit minor of size equal to that dimension proves saturation. Matrix entries below are polynomial coefficients, without evaluation at residue field points.

By the exterior Cauchy identity in characteristic zero, the summands for the two general linear groups have partitions $\lambda$ and $\lambda^t$ in a $d$ by $r$ rectangle and its transpose. We count semistandard tableaux of shape $\lambda^t$ on $r$ letters, weakly increasing along rows and strictly increasing down columns. For $\SL_d$, invariance on the first factor requires $\lambda=(a^d)$, with multiplicity one. For the isometry group of a symmetric or alternating form the multiplicity is at most one. In the symmetric case all entries of $\lambda$ must be even, and in the alternating case adjacent pairs of entries must agree, starting with the first two.

For the latter bounds pair a translate of a fixed vector with a highest weight covector. The resulting map on fixed vectors is injective by irreducibility. The functions obtained on the orbit of nondegenerate forms have one triangular character. Triangular congruence has a dense orbit, by symmetric elimination with one-dimensional pivots, or alternating elimination with consecutive two-dimensional pivots. Thus the space has dimension at most one. The diagonal stabilizer contains independent signs in the first case and reciprocal pairs in the second. Triviality of the character on these subgroups gives the stated conditions, unchanged by dualizing and reversing the weights.

For leading monomials in a matrix $Y$ first favor higher total degree in earlier columns, lexicographically. Break ties by the variable exponents in column-major order, favoring earlier rows. A minor using the first $j$ columns has diagonal leading term. Consequently the product of these leading terms, one per column of a tableau $T$ of height $j$ in that column, is
\begin{equation}\label{eq:tableau}
 \prod_{(i,b)\in T}Y_{T_{ib},i}.
\end{equation}
It recovers every sorted row, so distinct tableaux give distinct monomials.

For $\Sp_{2m}$ use letters $x_{a,i},y_{a,i}$ in the $i$-th copy for $1\le a\le m$. With $X$ a generic symmetric $r$ by $r$ matrix, take the exterior-valued polynomial
\begin{equation}\label{eq:sym}
 \prod_{a=1}^m\prod_{i,j=1}^r (1+X_{ij}x_{a,i}y_{a,j}).
\end{equation}
Its coefficient vectors are products of the divided powers in the statement. Indeed the individual degree-two monomials commute and square to zero. The diagonal class is $\sum_a x_{a,i}y_{a,i}$ with no factor of two. In the basis of exterior monomials the nonzero rows of this coefficient matrix are the polynomials obtained as products of at most $m$ arbitrary minors of $X$, up to signs. Each $a$ contributes the minor on the chosen $x$ and $y$ subsets by the determinant expansion.

The tableaux to count have even row lengths and width at most $2m$. Pair consecutive columns, of equal heights, and take the minors with row and column sets given by those two columns. Substitute $X=YY^t$ for a generic $r$ by $r$ matrix. In Cauchy--Binet the earliest common column set is the unique leading choice by column degrees. The two flag minors then give the leading terms in \eqref{eq:tableau} with unit coefficient. Thus the selected rows are independent in every characteristic, including two.

For $\SL_d$ first replace $\bigwedge^k V_0^\vee$ by $\bigwedge^{d-k}V_0$ using the unimodular volume. In degree $ad$ take a product of $a$ volumes, each evaluated under the map $V_0\to V_0^{\oplus r}$ with one column of an $r$ by $a$ matrix $Y$ of indeterminates for coefficients. These polynomial coefficients are available by multidegree projection on each separate volume, then multiplication. The nonzero row polynomials are products of $d$ maximal minors of $Y$, one for each basis letter of $V_0$. The tableaux of shape $(d^a)$ select such products and the unit leading terms are again \eqref{eq:tableau}. In other degrees there are no invariants after the replacement.

For the full orthogonal group use a basis with diagonal inverse form entries $b_a$ that are units, and letters $z_{a,i}$. This time take $X$ generic skew-symmetric and use
\begin{equation}\label{eq:skew}
 \prod_{a=1}^d\prod_{i<j}(1+X_{ij} b_a z_{a,i}z_{a,j}).
\end{equation}
The columns are products of divided powers of the pair tensors. The nonzero rows are products of at most $d$ principal Pfaffians up to units. The tableaux have even column heights and width at most $d$. Take the Pfaffian indexed by each column. Substitute $X=YJ_0Y^t$ where $J_0$ pairs consecutive letters by the standard alternating form and $Y$ has $r$ rows and even width at least $r$. The Pfaffian expansion sums the minors of $Y$ on unions of complete pairs of columns. This follows by exterior multiplication in characteristic zero and hence as an integral polynomial identity. Taking the earliest columns gives \eqref{eq:tableau} with unit coefficient once more.

For $\SO_d$ split the invariant lattice by a diagonal reflection into the trivial and determinant types for the full orthogonal group, possible since $2$ is a unit. Exterior duality in any one copy interchanges these types by replacing $k$ by $d-k$. The empty product needs no such operation. This proves the proposition.
\end{proof}

\begin{proposition}\label{prop:all}
On any product $Z$ of the intermediate curves of $Y\to X$ and their Jacobians, all invariants of $\G_G(V)$ are algebraic over $O$. On any one such cover the construction works simultaneously for all products and all permitted coefficient primes after a single finite extension of a field of definition. Over $\Q_\ell$ one needs only $\ell$ different from the ground characteristic.
\end{proposition}

\begin{proof}
First take powers of $\Jac Y$. Use a distinct auxiliary copy of the Jacobian for each selected multiplicity lattice, placing the latter by matrix units of $O[G]$. When exterior powers from different summands are needed in one Jacobian, apply Lemma~\ref{lem:fourier} to the map on $H^1$ sending their direct sum into these summands. On exterior products it has coefficient one in the indicated placement. Thus we can use multidegrees on different auxiliary factors throughout.

Here are details of the pair and volume operations of Proposition~\ref{prop:int}.
\begin{enumerate}
\item The principal polarization pairs opposite types perfectly. For two multiplicity copies project the Poincar\'e divisor and its divided powers on two Jacobians by rank-one deck matrices on the two indices, choosing covectors paired to one under the inverse deck form. This gives the pair tensor and its divided powers, by Lemma~\ref{lem:fourier}.
\item For a single copy of symplectic type on the multiplicity side choose a covector of unit norm for the symmetric inverse form on its deck index. At odd $\ell$ this follows by diagonalization. When $\ell=2$ the only self-dual type is trivial and the index has rank one. Project the divided powers of theta by the exterior powers of the corresponding rank-one matrix. This gives the diagonal class of \eqref{eq:sym} and its divided powers up to units. Restricting the cross term along a diagonal would have introduced a factor two.

\item The volumes are those of Proposition~\ref{prop:volume}. Split one by exterior coproduct between two factors and use Fourier duality and integration on the first to contract against its input. This realizes the maps between degree $k$ and complementary degree on the chosen copies. Use the opposite volume for the inverse. The input slot must be paired perfectly with the first portion of the volume. In particular, when the multiplicity has symmetric form the deck form is alternating, so we take two deck lines paired to one. A single line in the alternating space would give zero.
\end{enumerate}
Thus the spanning classes of Proposition~\ref{prop:int} are algebraic. This includes all products in the exterior algebra by cup product and the cohomology ring description for abelian varieties.

For an intermediate $Y/S$ the pullback embeds its first cohomology as the invariant summand for $S$. On Jacobians use pullback along the norm homomorphism, and conversely pullback along the homomorphism of Jacobians induced by curve pullback. The composite on degree $j$ is multiplication by $|S|^j$, a unit. In curve slots degrees zero and two use the unit and a point, and degree one uses Abel pullback from the Jacobian. The degree-one projector on a curve is integral by the diagonal and point projectors. This proves the assertion for $Z$.

For the field statement define the cover, action and quotients over one finite extension and choose a point on $Y$ giving all the base points by projection. For each cyclic cover used in Section~\ref{sec:det}, select a lift of its canonical projective space under the torsor \eqref{eq:quot}. A point in the fibre over one rational point of that projective space suffices by uniqueness of the geometric section through it. This costs an extension of degree dividing the cyclic order. There are only finitely many subgroup and kernel choices. The remaining morphisms and cycles are defined over this same field. The coefficients and matrix units are scalars in combinations of those cycles and require no extension of the ground field.
\end{proof}

\begin{proof}[Proof of the cycle assertions of Theorems~\ref{thm:main} and~\ref{thm:handle}]
For several $p$-group covers take their connected compositum over the geometric base. Its group is a subgroup of the product of the groups and hence a $p$-group. In Theorem~\ref{thm:handle} use the joint quotient as stated. After finite extension the covers and intermediate maps are defined over the chosen field.

In positive characteristic a class with finite Galois orbit is fixed by the connected geometric image. By the monodromy result and Proposition~\ref{prop:all} it is algebraic over the one indicated extension. Coefficient descent from $O$ to $\Z_\ell$ follows by a $\Z_\ell$-linear retraction taking $1$ to $1$, since the element $1$ is primitive. This proves \eqref{eq:integral}. With rational coefficients trace descends any invariant class. More generally one can first extend the field of definition by finitely many independent parameters and finite choices when identifying the parameter of the cover. Algebraicity over an algebraically closed extension descends to the original algebraic closure by spreading a cycle over a connected smooth variety and taking a closed point, using constant cohomology.

In characteristic zero we spell out the algebraic meaning of very general in the monodromy comparison, cf.\ \cite[Theorem 1]{andre}. Work with a moduli point generic over $\Qb$. Choose the free anchor independently generic over a countable field of definition of the curve and cover. Every lift to the finite based cover parameter is then generic on its component. Take a number field model of a smooth chart. At the resulting complex realization, the Hodge tensors of $H^1(Y)$, written using polarization as classes on powers of its Jacobian with Tate twists, have finite Galois orbit over the finitely generated generic field by Deligne \cite[Proposition 2.9, Remark 2.10 and Theorem 2.11]{abs}. Hence connected geometric monodromy fixes all these tensors by comparison. By the tensor characterization it lies in the Hodge group. The choice of anchor leaves the Hodge structures unchanged, and on the unpointed moduli space we have excluded just a countable union of proper algebraic subsets. Conversely the deck action, polarization and algebraic volumes put the connected Hodge group in $\G_G(V)$. Hence equality holds. Apply Proposition~\ref{prop:all} over $\Q$ and at each allowed prime. The lattice of integral Hodge classes modulo classes of integral cycles is finitely generated, and its completion vanishes at each such prime. This proves Theorem~\ref{thm:handle}.
\end{proof}

\begin{corollary}\label{cor:index}
In the setting of Theorem~\ref{thm:main} or Theorem~\ref{thm:more}(1), suppose the common Galois cover $Y$ and its constant deck action are defined over $K$. For products of the $K$-curves $Y/S$ with $S\le G$ and their Jacobians, \eqref{eq:integral} holds over $K$ itself whenever $\ell\nmid|G|$ and the index of $Y/K$ is prime to $\ell$. In particular this holds for $\ell\nmid |G|(2g-2)$, with $\ell\ne p$ throughout.
\end{corollary}

\begin{proof}
Choose a closed point of $Y$ of degree prime to $\ell$. The further extensions in Proposition~\ref{prop:all} have degree prime to $\ell$ as well. Apply trace to the representing cycles and divide by this unit. A canonical divisor on $Y$ has degree $|G|(2g-2)$.
\end{proof}

\section{Supports and integral coniveau}\label{sec:level}

We give the stronger filtration assertions in Theorem~\ref{thm:more}(2). Let $Z$ be a product as in Proposition~\ref{prop:all}, and $D=\dim Z$. Take cohomology over the algebraic closure. Let $N^c H^i$ be generated by classes vanishing off supports of codimension at least $c$. Let $\widetilde N^c H^i$ be generated by proper pushforwards from smooth projective varieties of dimension $D-c$. Allowing smaller dimensions gives the same subgroup by taking products with projective spaces. These are the coniveau and strong coniveau filtrations of \cite{bo,ss}. We suppress Tate twists in the notation for their underlying modules. We take $0\le c\le D$.

On rational cohomology define $B^c H^i$ as follows.
\begin{enumerate}
\item Over $\C$ use the largest rational sub-Hodge structure of types $(a,b)$ with $a,b\ge c$.
\item In positive characteristic take the sum of the $\Q_\ell$-subspaces stable under Galois after finite extension and satisfying the following test. On a smooth integral model of the field after extension, on some dense open, every eigenvalue $\alpha$ of geometric Frobenius on the subspace at every closed point satisfies
\begin{equation}\label{eq:frob}
                    \alpha/q^c\quad\text{is an algebraic integer},
\end{equation}
where $q$ is the cardinality of that residue field. Use a model carrying the smooth proper family and the sub-local system. This is a function-field version of the effectivity condition of \cite[Conjecture 1.3]{mr}. The test is unchanged on passing to further finite extensions and shrinking appropriately, since it is unchanged on taking corresponding powers of $\alpha$ and $q$.
\end{enumerate}
We extend $B^c$ to a lattice by intersection.

Suppose throughout this section that there are no symplectic deck representations among the irreducibles. Over a splitting field the factors of $\G_G(V)$ are $\Sp_{2m}$ and $\SL_{2m}$ with possibly different $m$. Consider the cocharacter $h$ with $m$ entries $1$ and $m$ entries $-1$ on each standard module, taken dominant. For a dominant weight $\lambda$ put
\begin{equation}\label{eq:cost}
 s(\lambda)=\langle\lambda,h\rangle
   =\sum_{\text{type C}}\sum_{j=1}^{m} j a_j
     +\sum_{\text{type A}}\sum_{j=1}^{2m-1} \min(j,2m-j)a_j ,
\end{equation}
where the $a_j$ are fundamental weight coefficients within each factor.

\begin{theorem}\label{thm:support}
Assume the hypotheses of Theorem~\ref{thm:handle} at a very general point, or of Theorem~\ref{thm:main} with $f=g$, including its extension in Theorem~\ref{thm:more}(1). Under the representation hypothesis above we have
\begin{equation}\label{eq:strong}
 \widetilde N^c H^i(Z)=N^c H^i(Z)=B^c H^i(Z)
   = H^i(Z)\cap \bigoplus_{s(\lambda)\le i-2c} H^i(Z)_{\lambda}.
\end{equation}
The right side uses rational isotypic components after splitting the group. In the Betti case the equality holds over $\Z[1/|G|]$. In the \'etale case it holds over $\Z_\ell$ for $\ell\nmid p|G|$ and over $\Q_\ell$ for every $\ell\ne p$. For $u=i-2c\ge0$ the common module is generated by images of $H^1(Y)^{\otimes u}$ under algebraic correspondences from $Y^u$ of codimension $i-c$ on $Y^u\times Z$.
\end{theorem}

\subsection{Upper bounds}

The inclusion $\widetilde N^c\subset N^c$ follows from support. For $N^c\subset B^c$, stratify a support into smooth locally closed pieces and use localization and purity. In the complex case each term of codimension $b$ comes with a shift of Hodge types by $(b,b)$ on cohomology of a smooth variety. Mixed Hodge theory gives the inclusion \cite{delss,deliii}. In positive characteristic spread the supports after finite extension and shrink for lissity and base change on cohomology with supports, using the localization triangle and generic base change. Their images are then sub-local systems. At a closed point the terms from a smooth stratum of codimension $b$ carry a twist $(-b)$. Ordinary cohomology of the stratum has integral Frobenius eigenvalues. Indeed take an alteration of a projective compactification, smooth with strict normal crossings boundary above the complement \cite[Expos\'e X, Theorem 2.1]{ilo}. On the open, proper pullback is injective rationally by the degree formula. On the altered variety use the Gysin sequence successively for the smooth boundary components and their intersections, starting with integrality for smooth projective varieties \cite[Theorem 1.6]{weil}. One can pass to a finite residue field extension throughout. This proves \eqref{eq:frob} for the support image.

In characteristic zero the complexified Hodge circle is conjugate to $h$. The multiplicities of the two weights on each standard module are equal by the determinant class and polarization. In a simple constituent of highest weight $\lambda$ the two extreme values on $h$ are $\pm s(\lambda)$, since $-h$ is Weyl conjugate to $h$. The smallest Hodge index in degree $i$ is $(i-s(\lambda))/2$. Every rational sub-Hodge structure is stable under the full Hodge group. This gives the desired upper bound on $B^c$.

In the ordinary case the whole covering curve is ordinary at the generic point. Indeed at the split degeneration all normalization components are rational, and Frobenius is bijective on the first structure sheaf cohomology of the graph. Use openness of the invertible Hasse--Witt condition. Work over a field defining the deck action and the determinant cycles. On a sufficiently small open take any ordinary closed fibre. Its semisimple Frobenius on $H^1$, divided by $q^{1/2}$, belongs to $\G_G(V)$ by the pairing and determinants. At any place above $p$, normalize the valuation by $v(q)=1$. Before division the slopes on each standard module are zero and one, necessarily $m$ of each by its determinant. Thus on a torus containing the normalized element, valuation on characters is conjugate to $h/2$. On degree $i$ the unnormalized minimum in type $\lambda$ is
\begin{equation}\label{eq:minimum}
                          (i-s(\lambda))/2.
\end{equation}
Indeed the cohomology action in this degree is $q^{i/2}$ times the normalized action, also in degree-two curve slots. Every subspace in the definition of $B^c$ is stable under connected geometric monodromy. The normalized element acts through that very group, hence trivially on the multiplicity spaces of its isotypic decomposition. Consequently \eqref{eq:minimum} applies to any simple summand present in the subspace. A single ordinary closed point in the common open gives the upper bound. We do not apply the conjecture to an individual closed fibre.

\subsection{Reaching the full lattice}

Use a splitting discrete valuation ring $O$ at an allowed prime as in Section~\ref{sec:integral}, with fraction field $E$ and residue field $k$. For the proof we can make a faithfully flat unramified extension to have $k$ algebraically closed. Use the split product group scheme $H$ of the symplectic and special linear factors, acting on the lattices via the standard and dual modules. Put $W=H^1(Y,O)$ and $M=H^i(Z,O)$. Let $M_{\le u}$ be the intersection in \eqref{eq:strong} over $O$.

\begin{lemma}\label{lem:truncate}
For $u=i-2c\ge0$ and $T=W^{\otimes u}$ one has
\begin{equation}\label{eq:truncate}
              M_{\le u}=\sum_{\phi\in\Hom_H(T,M)}\phi(T).
\end{equation}
\end{lemma}

\begin{proof}
In characteristic zero each constituent of $M$ has $s(\lambda)\equiv i\bmod 2$, from the action of $h(-1)$. Each constituent in $T$ has $s(\lambda)\le u$. This gives the inclusion from right to left.

We recall the modular facts needed for the converse. Write $\Delta(\lambda)$ and $\nabla(\lambda)$ for Weyl and induced modules. In a good filtration the successive quotients are induced modules. By the good filtration theorem for tensor products, both $W_k$ and $M_k$ have good filtrations, since they are built by sums and tensor products from exterior powers of standard and dual modules. See \cite[2.2.3--2.2.4 and 3.2.2]{hm}. For symplectic exterior powers see \cite[Proposition 6.3.5]{mc} and the proof in Section~\ref{sec:spfil} below. Dually $T_k$ has a Weyl filtration. We use
\[
 \dim\Hom_{H_k}(\Delta(\lambda),\nabla(\mu))=\delta_{\lambda\mu},
 \qquad
 \operatorname{Ext}^1_{H_k}(\Delta(\lambda),\nabla(\mu))=0
\]
and ordering of good filtrations by a linear extension of dominance, smaller weights first \cite[II.4 and II.6.20]{jantzen}. See also \cite[(2.1.a)]{mc} and the proof of \cite[2.2.4]{hm}. In the ordering statement adjacent inverted layers split. These assertions pass to products.

Reduction of $\Hom_H(T,M)$ surjects onto $\Hom_{H_k}(T_k,M_k)$. Indeed the former lattice is saturated in the space of linear maps, since the equivariance equation has torsion-free target by flatness of $H$. Its rank is the Hom dimension over $E$. The two displayed identities compute the Hom dimension over $k$ as the dot product of the Weyl and good filtration multiplicities. The characters agree with those in characteristic zero, giving exactly the same dimension.

Order a good filtration of $M_k$ with all the layers of $s(\lambda)\le u$ first, possible by dominance of $h$. The resulting initial submodule has dimension $\rank_O M_{\le u}$. For each such layer there is a surjection $T_k\to\nabla(\lambda)$. For a fundamental weight in type A use the exterior quotient in the smaller degree, using the dual module if necessary. For type C take the exterior quotient of degree $j$ followed by its top induced quotient of weight $\omega_j$. Tensor these maps and use the surjective Cartan product \cite[2.2.4]{hm}. All the necessary standard and dual modules occur in $W_k$. This uses $s(\lambda)$ slots. Evaluate the remaining even number of slots in pairs by the perfect polarization.

Each surjection onto a layer lifts to the corresponding filtration step by the $\operatorname{Ext}^1$ vanishing against the preceding submodule. Induction shows that images of such maps span the entire initial submodule. Lift the maps into $M$ by the Hom assertion. Their images lie in $M_{\le u}$, which is saturated by definition. Equality of dimensions after reduction and Nakayama's lemma prove \eqref{eq:truncate}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:support}]
For $u<0$ the upper bound gives zero. Otherwise each $\phi$ in Lemma~\ref{lem:truncate} represents an integral invariant on $Y^u\times Z$ in degree $u+i$ by perfect duality on the degree-one slots. By Proposition~\ref{prop:all} it is an algebraic correspondence of codimension $i-c$. Every component of such a cycle has dimension $D-c$. Resolve the component in characteristic zero. In positive characteristic take a smooth projective alteration of degree $e$ prime to $\ell$ by \cite[Expos\'e X, Theorem 2.1]{ilo}. If $a,b$ are the maps to $Y^u,Z$, the correspondence acts by $e^{-1} b_*a^*$, with $e=1$ for a resolution. Thus every image belongs to strong coniveau, as in \cite[Lemma 2.2]{ss}. This proves \eqref{eq:strong} by the upper bounds and faithfully flat descent. The Betti assertion follows by completion at each allowed prime. At primes dividing $|G|$ the rational assertion needs only the characteristic-zero tensor argument of the lemma. In fact the fundamental exterior powers and Cartan product show that every indicated constituent occurs in $T_E$, and semisimplicity gives every map to its copies in the target.
\end{proof}

\subsection{The symplectic exterior filtration}\label{sec:spfil}

Here is a direct verification of the good filtration used in Lemma~\ref{lem:truncate}. For a symplectic space $U$ of dimension $2m$ with paired basis $x_j,y_j$, let $\Omega=\sum_j x_j\wedge y_j$. For $0\le a\le m$ put
\begin{equation}\label{eq:spquo}
 Q_a=\bigwedge^a U\,\bigg/\sum_{b>0}
        \Omega^{[b]}\wedge\bigwedge^{a-2b}U,
\end{equation}
with divided powers as before. We show $Q_a=\nabla(\omega_a)$, taking $\omega_0=0$.

Fix the positions and choices of the $h_0$ single letters in a basis monomial, leaving $q=m-h_0$ possible complete pairs of which $r=(a-h_0)/2$ are chosen. Thus $2r\le q$. Write $e_B$ for the vector indexed by an $r$-subset $B$ of $\{1,\ldots,q\}$. The relations in this block include
\[
              b_A=\sum_{B\supset A,\ |B|=r}e_B,\qquad |A|<r.
\]
Use consecutive letters for every complete pair. Call $A=\{a_1<\cdots<a_j\}$ admissible if $a_i\ge2i$. With $b_A=e_A$ when $|A|=r$, the $b_A$ for admissible $A$ of sizes at most $\min(r,q-r)$ form a unimodular basis for all $q,r$ with $0\le r\le q$. Indeed for $2r\le q$ and $r>0$ split rows and columns by containment of $q$. The matrix is block triangular with diagonal bases for $(q-1,r)$ and $(q-1,r-1)$, including $2r=q$. For $2r>q$ complementation takes $b_A$ to $\sum_{A'\subseteq A}(-1)^{|A'|} b_{A'}$ at level $q-r$, triangular since subsets of admissible sets are admissible. This proves the assertion inductively starting at $r=0$. Applying it at level $r-1$ shows that for $r>0$ the relations have rank at least $\binom q{r-1}$.

By symplectic duality the span of the orbit of $x_1\wedge\cdots\wedge x_a$ annihilates the relations, since isotropic wedges kill all positive divided powers by Pfaffian expansion. For each admissible $r$-set $B=\{b_1<\cdots<b_r\}$ choose distinct $a_i<b_i$ outside $B$, possible successively. Multiply the single letters by
\[
              \prod_i(x_{b_i}\wedge y_{b_i}-x_{a_i}\wedge y_{a_i}).
\]
These vectors have distinct leading terms $e_B$ in the order favoring larger indices. Each difference is a sum of isotropic two-wedges, by expanding $(x_b+x_a)\wedge(y_b-y_a)$ and removing the cross terms. Disjoint supports therefore place the products in the orbit span. They exhaust the dimension bound in each block. The annihilator is precisely the orbit span, of dimension $\binom{2m}a-\binom{2m}{a-2}$ by summation, with negative lower indices giving zero. This is the Weyl dimension. The map from the Weyl module onto the highest vector span is an isomorphism, proving the assertion by duality.

Finally filter $\bigwedge^a U$ by the sums of the images in \eqref{eq:spquo} for $b\ge j$, starting at $j=0$. By divided-power multiplication the successive quotients are quotients of $Q_{a-2j}$. Their dimension bounds telescope to the dimension of the whole space, so all the maps are isomorphisms. For $a>m$ use exterior duality and the symplectic form.

\newpage
One needs care with the stronger exact sequence printed in \cite[3.2.3]{hm}. For example, in characteristic three when $m=a=6$, no symplectic equivariant map $\bigwedge^4 U\to\bigwedge^6 U$ is injective. On the zero weight spaces such a map commutes with permutations of the six pairs. Its matrix entries depend only on the intersection size of a two-set and a three-set. In each row the counts for intersection sizes $0,1,2$ are $3,9,3$. Thus it kills the nonzero sum of the source pair monomials. The filtration above uses all positive divided powers.

\section{Global fields and lifts}\label{sec:global}

Here are arithmetic versions of the results. A bound on the order of a cover is used to handle finitely many covers in one specialization. There is no bound on the powers thereafter.

\begin{theorem}\label{thm:global}
Fix $g\ge3$ and a bound $b$.
\begin{enumerate}
\item In characteristic $p$ fix $2\le f\le g$. On each component of the rank stratum there is a Zariski dense set of moduli points of transcendence degree one satisfying Theorem~\ref{thm:main} simultaneously for all connected \'etale $p$-group covers of order at most $b$. If $f=g$ the conclusions of Theorem~\ref{thm:support} hold when its representation hypothesis is satisfied.
\item In characteristic zero there is a Zariski dense set of algebraic moduli points for which every handlebody quotient of order at most $b$ has the Hodge and endomorphism conclusions above. The connected arithmetic monodromy on first cohomology at every prime is $\mathbb G_m\G_G(V)$, with $\mathbb G_m$ acting by scalars. The integral Tate conclusion of Theorem~\ref{thm:main} holds away from $|G|$, and Theorem~\ref{thm:support} holds in Betti cohomology under its representation hypothesis. Here the order bound applies to a common handlebody quotient when using several covers.
\end{enumerate}
The base curves can be taken over extensions of $\F_p(t)$ or $\Q$ of degree bounded independently of $b$. For $g=3$ in the ordinary case and $g=3$ in characteristic zero one can use smooth plane quartics over $\F_p(t)$ and $\Q$, respectively. These field bounds concern the base curves. The finite extensions for defining covers and cycles can be larger.
\end{theorem}

\subsection{A test at a single prime}

Write $U_\ell=\mathbb G_m\G_G(V_\ell)$ on $V_\ell=H^1(Y,\Q_\ell)$, where the base curve has genus at least three. Over any finitely generated field of definition, the connected arithmetic group lies in $U_\ell$, by the deck operators, the pairing and the determinant classes with their Tate twists. Indeed after dividing a similitude by a square root of its multiplier, one gets an isometry with determinant one on the multiplicity spaces. The choices of square root differ by the common scalar $-1$, which is in $\G_G$.

\begin{lemma}\label{lem:oneprime}
Over a global field, equality of the connected arithmetic group with $U_{\ell_0}$ at one coefficient prime implies equality at every coefficient prime different from the field characteristic.
\end{lemma}

\begin{proof}
We include the Frobenius torus argument of Serre in the form we need, compare \cite[Section 3.1]{tang}. Write $n=\dim V_{\ell_0}$ and $r=\rank U_{\ell_0}$, the absolute rank, independent of the coefficient prime by \eqref{eq:cw}. After finite extension take connected arithmetic image in the sense of Zariski closure at $\ell_0$. At places of good reduction away from $\ell_0$ the $n$ Frobenius eigenvalues, with repetitions, are algebraic integers of absolute value $q^{1/2}$ in every complex embedding \cite[Theorem 1.6]{weil}. At each such place their joint splitting field has degree at most $n!$. The valuations above the residue characteristic with $v(q)=1$ are Newton slopes, in $[0,1]$ with denominators at most $n$, by the comparison for abelian varieties and the slope decomposition \cite{km,katz}. All other finite valuations vanish by the pairing.

The lattice of multiplicative relations modulo roots of unity is the integral kernel of the matrix of these valuations. Indeed a vector in this kernel has coordinate sum zero, by the product formula applied to the corresponding unit, and the unit has absolute value one at every archimedean place. Apply Kronecker's theorem. The matrices have only finitely many possibilities, and the orders of the roots of unity are uniformly bounded by the field degree bound in the sense that they divide a fixed integer.

Failure of the eigenvalues to have multiplicative rank at least $r$ is therefore contained in a proper closed conjugation-invariant subset of $U_{\ell_0}$. For each possible kernel of rank greater than $n-r$, impose the multiplicative equations for a basis raised to the fixed common exponent, in all possible orderings of the eigenvalues. These conditions are closed on characteristic polynomials with nonzero constant term by the finite symmetric quotient. Each is proper on a maximal torus, since the $n$ weights there span rank $r$. Chebotarev density gives good places outside this union, avoiding also any prescribed second prime $\ell$. At any such place the same polynomial at $\ell$ gives a torus of dimension at least $r$ in the connected group, by taking the connected closure of powers of the semisimple part. This proves rank equality.

All these groups are reductive by the semisimplicity theorem for abelian varieties. By the homomorphism theorem of Tate, Faltings, Zarhin and Mori in the respective cases \cite{faltings,tate,z76,z75}, with the characteristic-two argument in \cite[Introduction, no.~10 and Chapter VI, Section 5]{mb}, the commutant of the connected group is the geometric endomorphism algebra of the Jacobian with coefficients extended, acting contravariantly \cite[Section 1]{zarhin}. Apply the theorem over a finite extension killing components and defining all endomorphisms. At $\ell_0$ the commutant is the deck algebra. Thus it is the deck algebra at every prime by dimension. Zarhin's rank and centralizer lemma \cite[Section 5]{zkey}, also stated in \cite[Lemma 3.2.3]{tang}, gives equality with $U_\ell$.
\end{proof}

\subsection{Specializing a finite list}

\begin{proof}[Proof of Theorem~\ref{thm:global}]
Take a smooth geometrically integral parameter $S$ carrying the base curve with an anchor, dominant on the chosen moduli component with free marking. Start over a finite field in positive characteristic, or a number field in characteristic zero. An \'etale chart and shrinking suffice. Choose a dominant generically finite separable map from $S$ to affine space, \'etale and finite over a dense open after shrinking. Choose the constant field and these data before choosing the covers. We may shrink the affine open further by removing the images of bad closed subsets under the finite maps, without changing the initial degree. Always include the identity cover in the list.

In positive characteristic trivialize the finite lists of based covers of orders up to $b$ over a connected finite \'etale parameter $S'$ above a dense open of $S$, by Lemma~\ref{lem:extend}. Include their connected compositum, with its maps, after further finite choice. One can do this with the same parameter lemma by including all groups up to the order of the product. In characteristic zero use all finite quotients of order at most $b$ with chosen labels. The list is finite by finite generation of the topological surface group, and the based parameters are finite \'etale over a dense open by spreading the finite list and its identifications. Equivalently use the locally constant finite sets of epimorphisms in the smooth proper family. Retain, for the monodromy test, every member on the chosen geometric parameter component whose topological orbit contains a handlebody quotient. The property is invariant under topological transport, allowing the handlebody to vary.

Fix $\ell_0$. Let $\Gamma$ be the joint arithmetic image on $S'$ on the $H^1$ lattices. For each cover, including the compositum in positive characteristic, the connected algebraic group is $U_{\ell_0}$ by geometric monodromy and infinitude of the multiplier. Finite extension preserves this assertion.

As in Serre's specialization argument, compare \cite[Section 1]{cad}, some finite quotient of $\Gamma$ tests surjectivity of closed subgroups. Take an open normal pro-$\ell_0$ congruence subgroup $P$ of $\Gamma$. Its Frattini subgroup $\Phi(P)$ is characteristic and open. Indeed for $j\ge2$ filter $P$ by $P_j=P\cap(1+\ell_0^j M_n(\Z_{\ell_0}))$, using here $n$ for the combined lattice rank. Under the leading coefficient maps into $M_n(\F_{\ell_0})$, the successive spaces $P_j/P_{j+1}$ form an increasing sequence by taking $\ell_0$-th powers, hence stabilize. Successive approximation shows that the closed subgroup generated by the $\ell_0$-th powers in $P$ contains $P_j$ for all large $j$. This subgroup is contained in $\Phi(P)$. A closed subgroup surjecting on $\Gamma/\Phi(P)$ meets $P$ in a subgroup surjecting on $P/\Phi(P)$, so contains $P$ and equals $\Gamma$.

Let $S''\to S'$ be the connected finite \'etale cover for this quotient. In positive characteristic extend constants from the finite field $k$ to $k(t)$, retaining integrality by pure transcendence. Apply Hilbert irreducibility \cite{fj} over this global field, or over the original number field, to the composite finite \'etale map from $S''$ to the open of affine space. There is a Zariski dense set of rational parameters with integral fibre. Over $k(t)$ one may apply \cite[Theorem 1.1 and Corollary 1.3]{be} to a primitive element after shrinking. The fibre need only be integral over the parameter field. Above each, the point on $S$ has degree bounded by the initial map degree. At the point on $S'$ the Galois image surjects on the test quotient by connectedness of the fibre of the Galois cover $S''\to S'$. It therefore equals $\Gamma$. The points obtained are dense on $S$ since a proper closed subset cannot dominate the affine open under a finite map. The argument tests all labelled covers on the selected geometric parameter component, since the trivialized lists exhaust the geometric fibres. In characteristic zero one may choose the embedding of a point on $S'$ into $\C$ over each chosen complex point of $S$ on the component, using the surjectivity of that component.

Apply Lemma~\ref{lem:oneprime}. In positive characteristic the connected geometric group then contains the derived group because the constant-field quotient is abelian. The upper bound gives equality. The moduli points cannot be constant, since after finite extension a constant curve would have commutative connected arithmetic group on its own first cohomology. In the ordinary case shrink $S'$ beforehand to keep the compositum ordinary. On passing to a quotient the induced connected full group is again full by retaining just the irreducibles factoring through that quotient.

In characteristic zero Hodge tensors in powers of the first cohomology are fixed by connected arithmetic monodromy with the appropriate twists, by Deligne's theorem on absolute Hodge classes applied to powers of the Jacobian \cite[Proposition 2.9 and Theorem 2.11]{abs}. Hence the Hodge group contains $\G_G$ by the tensor description of the Hodge group, and the reverse inclusion follows by the determinant classes. In both characteristics the earlier proofs of the endomorphism, cycle and support assertions now apply unchanged.

In genus three use an affine chart of quartics through a fixed rational anchor. The canonical model and projective changes of coordinates give dominance on pointed nonhyperelliptic curves. This open and, in positive characteristic, the ordinary open are dense by irreducibility \cite{dm}. The initial degree is one.
\end{proof}

\newpage
\subsection{Lifting the covering curve}

\begin{corollary}\label{cor:lift}
Let a connected finite \'etale $G$-cover in positive characteristic have the full connected geometric monodromy of Theorem~\ref{thm:main} at one prime. Suppose the genus of its base is at least three. Take any smooth proper equivariant lift over a mixed characteristic discrete valuation ring, with the specified geometric special fibre. The lifted cover and its Galois quotients over the lifted base satisfy the characteristic-zero conclusions in Theorem~\ref{thm:global}(2) for every complex realization, with no order bound. The cycle conclusions and, under the same representation hypothesis, the support conclusions hold for products of all intermediate curves and their Jacobians. For any subgroup $S\le G$ the connected arithmetic group for the intermediate curve is the image of $U_\ell$ on $V_\ell^S$, and its Jacobian has geometric endomorphism algebra $e_S\Q[G]e_S$, where $e_S=|S|^{-1}\sum_{s\in S}s$. Arithmetic statements refer to finitely generated fields of definition.
\end{corollary}

\begin{proof}
The action stays free since any fixed locus is proper with empty special fibre. The quotient is a smooth proper curve and the map a finite \'etale torsor. Such lifts exist over Witt vectors of the algebraically closed residue field by lifting the base curve, lifting the \'etale cover on the thickenings and algebraizing.

Spread the data over a finitely generated integral $\Z$-subalgebra of the valuation ring, with the comparison prime $\ell_0\ne p$ inverted. Localize away from the centre as needed for smooth proper models and normalize in the fraction field, still inside the valuation ring. The residue field at the centre is finitely generated and gives the specified special object after geometric extension. Connected images are unchanged on comparing finitely generated fields of definition in a common finitely generated overfield, including the coefficients of an isomorphism. Thus the residue arithmetic group contains $\G_G$ in its identity component. The generic image contains the image at the centre up to choice of path, by normality and smooth proper base change. Hence the generic connected arithmetic group is $U_{\ell_0}$.

If the generic field has positive transcendence degree, use the same finite quotient and Hilbert argument on a smooth model over a number field to obtain a number field specialization with that image at $\ell_0$. Lemma~\ref{lem:oneprime} applies to the specialization. Normality and smooth proper base change put these connected groups in the generic groups for every prime, including $p$ on this characteristic-zero model. Equality follows from the upper bound. Conclude by absoluteness and the cycle and support arguments above. For an intermediate curve, norm and pullback give the idempotent $e_S$ up to the degree factor, so restriction gives the projected group and the indicated corner algebra. For $S$ normal exactly the types of $G/S$ survive, giving the full group for that quotient and the algebra $\Q[G/S]$. The qualifier on fields is essential. For instance over the fraction field of a strictly henselian valuation ring of good reduction the prime-to-residue-characteristic representations are trivial.
\end{proof}

\newpage
\section{Simple Pryms and the first classes beyond divisors}\label{sec:prym}

We describe examples with endomorphism field fixed and the first exceptional codimension unbounded. For an abelian variety write $\mathcal T^j_\ell$ for the rational classes of degree $2j$ with twist $j$ having finite Galois orbit, and $\mathcal D^j_\ell$ for the subspace spanned by products of $j$ geometric divisor classes. The cycle assertions concern $\mathcal T^j_\ell$ itself. The quotient by $\mathcal D^j_\ell$ measures how much more than products of divisors is required. For the characteristic-zero antecedents of the determinant classes see \cite{schoen,pz,brauerh}. For families of Weil type from finite covers over $\C$, including the case of an imaginary quadratic field, see lelong\_ridge and cm\_symmetry\_scout \cite[Theorem D]{rs33}. Li \cite[Theorems 1.1 and 1.5]{li} studies rational and generalized Hodge for balanced ramified cyclic Pryms, including unbounded dimensions with $\Q(\sqrt{-3})$ fixed. For a transfer criterion for Weil classes from factors of covers of the line see Severn \cite[Theorem 1.1]{severn}. Here the base genus and the positive characteristic can both stay fixed while the dimensions grow, and the simultaneous assertion includes integral Tate classes.

\begin{theorem}\label{thm:simple}
Keep the hypotheses on $X$ of Theorem~\ref{thm:main}. Let $d=p^a$ with $a\ge1$, let $q=p^r>2$ and put
\[
                m=(g-1)d,\qquad h=1+(f-1)d.
\]
Over any connected \'etale cyclic cover $C\to X$ of degree $d$ one obtains at least
\begin{equation}\label{eq:number}
 \frac{p^h-p^{1+(f-1)d/p}}{d(p-1)}\,p^{(r-1)(h-1)}
\end{equation}
pairwise geometrically nonisogenous absolutely simple abelian varieties $A$ of dimension $m\varphi(q)$ and $p$-rank $(f-1)d\varphi(q)$ with geometric endomorphism ring $\Z[\zeta_q]$. They are the identity components of the kernels of norms for the last degree-$p$ step in cyclic covers of $C$ of degree $q$. For every $s\ge1$ and every $\ell\ne p$,
\begin{equation}\label{eq:first}
 \dim_{\Q_\ell}\mathcal T^j_\ell(A^s)/\mathcal D^j_\ell(A^s)=
 \begin{cases}
 0 & 0\le j<m,\\
 \displaystyle\varphi(q)\binom{2m+s-1}{s-1} & j=m .
 \end{cases}
\end{equation}
The integral Tate conclusion of Theorem~\ref{thm:main} holds on all mixed products of these varieties after one finite extension. For $f=g$ they are ordinary and \eqref{eq:strong} holds on the same products for every $\ell\ne p$. For fixed $d,q$ these conclusions hold also on the global function field examples of Theorem~\ref{thm:global} with a sufficiently large bound.
\end{theorem}

\begin{proof}
First we give the count. Work over $\overline K$. Write $\Pi$ for the cyclic group of $C/X$ and $R=\Z/q\Z$. There is a module isomorphism
\begin{equation}\label{eq:free}
 H^1_{\et}(C_{\overline K},R)\simeq R\oplus R[\Pi]^{f-1}.
\end{equation}
We include the calculation. For Shafarevich's freeness theorem see Crew \cite[Theorem 1.9]{crew}. For the equivariant Deuring--Shafarevich formula see Nakajima \cite{nak}, and for degree $p$ compare Cais and Ulmer \cite[(4.5)]{cu}.

Choose $f$ elements in the geometric fundamental group of $X$ forming a basis in its maximal elementary abelian $p$-quotient. Their images generate every finite $p$-quotient, by the maximal subgroup property. Restriction along the resulting homomorphism from the free group $F_f$ is therefore injective on homomorphisms to every finite $p$-group $P$. The count $|P|^f$ in Lemma~\ref{lem:extend} proves bijectivity. This also gives all cyclic covers in the assertion.

For the corresponding subgroups of index $d$, restriction is an isomorphism on homomorphisms to $R$. Indeed on either side the kernel of such a homomorphism contains a normal subgroup of the whole group of $p$-power index, by intersection of the $d$ conjugates. Use the bijection for this common finite quotient, respecting the map to $\Pi$, to obtain existence and uniqueness. The restriction commutes with the action of $\Pi$. Thus we can compute on the cyclic covering graph of the $f$-rose. One generator maps to a generator $\sigma$ of $\Pi$. The coboundary column on $R[\Pi]$ has this entry $1-\sigma$ up to convention, and all other entries are multiples of it. Subtract these multiples and take the cokernel to obtain \eqref{eq:free}.

Cyclic degree-$q$ covers of $C$ correspond to primitive vectors in \eqref{eq:free} modulo units, or free rank-one summands. Select those for which the reduced line modulo $p$ has trivial stabilizer in $\Pi$. A line with nontrivial stabilizer is fixed by the unique order-$p$ subgroup, pointwise since $\F_p^\times$ has order prime to $p$. Its fixed space has dimension $1+(f-1)d/p$. Each reduced line has $p^{(r-1)(h-1)}$ lifts, by normalizing a unit coordinate. The selected lines have orbits of length $d$. Choosing one in each orbit gives \eqref{eq:number}.

Take the common Galois cover $Y$ obtained from the maximal abelian exponent-$q$ quotient of the geometric fundamental group of $C$. Its kernel is characteristic there and hence normal over $X$. Write $G$ for the group over $X$ and $B$ for the subgroup over $C$, so $|G|=d q^h$. For a selected line choose a character $\chi$ of $B$ of order $q$ by identifying $R$ with the group of $q$-th roots of unity in a splitting coefficient field of characteristic zero. Set
\[
 S=\ker\chi,\qquad S'=\ker\chi^p,\qquad
 T=Y/S,\qquad T'=Y/S',\qquad
 A=\ker(\Jac T\longrightarrow\Jac T')^\circ ,
\]
using the norm. The norm has surjective differential since the dual map is pullback of regular differentials along a finite separable map. Here and below the connected kernel means the reduced identity component.

For a subgroup $J\subset G$ let $e_J$ be its averaging idempotent. In $H^1(Y)$ the summand for $A$ is the image of the self-adjoint idempotent $e_S-e_{S'}$. To check the integral assertion, write $u:\Jac T\to\Jac T'$ for the norm and $v$ for pullback. Then $uv=[p]$ and $[p]-vu$ lands in $A$ and is multiplication by $p$ there. Together with the analogous norm and pullback for $Y\to T$ this gives the summand description over $\Z_\ell$ and split maps of abelian varieties up to powers of $p$. In particular all the integral Tate assertions descend from the common cover. In each degree pullback by multiplication by a power of $p$ acts by a unit at $\ell$.

Over the splitting field the idempotent selects the characters $\chi^b$ for $b\in(\Z/q\Z)^\times$. The representations
\begin{equation}\label{eq:indprym}
                    R_b=\operatorname{Ind}_B^G \chi^b
\end{equation}
are irreducible of dimension $d$. Indeed the conjugate characters on restriction to $B$ are distinct and form one transitive orbit. The same argument shows that the $R_b$ are pairwise distinct, and distinct across the chosen lines. Within a line even stabilizing its reduction forces the conjugating coset in $\Pi$ to be trivial. Across lines a coincidence would identify the actual $R$-line orbits, even when the reductions coincide. On each $R_b$ the idempotent selects a single line, and on every other irreducible it vanishes by reciprocity. Thus
\[
 H^1(A)=\bigoplus_b W_{R_b},\qquad
 \dim W_{R_b}=2m .
\]
By Theorem~\ref{thm:main} the connected geometric group here is a product of independent $\SL_{2m}$, one per pair $b,-b$, acting by the standard and dual representations. We used $q>2$. Distinct chosen orbits give disjoint sets of factors.

The commutant on one $A$ has dimension $\varphi(q)$. The order-$q$ deck generator acts with all primitive eigenvalues and no others. It supplies $\Q(\zeta_q)$ inside the geometric endomorphism algebra, hence gives the whole algebra by the commutant bound. The order it supplies is already maximal. The field property proves absolute simplicity, and independence gives pairwise geometric nonisogeny.

The finite-orbit spaces are precisely the invariants under these special linear groups by the cycle result. In exterior degree below $2m$ the invariant spaces are generated by pair tensors, hence by divisors. In degree $2m$ the other possibilities are a volume on standard copies or a volume on dual copies for a single group. Indeed for equal numbers of standard and dual letters one has general linear invariants, spanned in characteristic zero by contractions. Otherwise the difference must be a nonzero multiple of $2m$ by the centre. In the latter case exterior Cauchy gives $\Sym^{2m}$ of the copy space for each choice of sign and factor. The multidegree differences separate these spaces from products of divisors. This proves \eqref{eq:first}.

By \eqref{eq:free} the $p$-rank of $C$ is $h$, as also follows from \cite[1.8.2]{crew}. Applying the same graph calculation to the two covers of $C$ gives ranks $1+(h-1)q$ and $1+(h-1)q/p$ for $T$ and $T'$, respectively, with the second formula immediate for $q=p$. Subtracting by the norm isogeny proves the asserted $p$-rank, so for $f=g$ each $A$ is ordinary.

In the ordinary case take for $W$ in Lemma~\ref{lem:truncate} just the selected standard and dual summands of $H^1(Y,O)$. Disjointness and self-adjointness give perfect pairings. Extend the intertwiners by zero on the complementary summands and include the target into powers of $\Jac Y$. Realize the correspondences from $Y^u$ by Proposition~\ref{prop:all}, pull back on the targets to the Pryms by the split maps and divide by the resulting unit. The source dimension is unchanged and unused factors impose no condition, even at $p=2$. For Theorem~\ref{thm:global} take the bound at least $d q^h$.
\end{proof}

In particular let $g=f=3$, $p=q=3$. For $d=3$ this gives $360$ pairwise nonisogenous absolutely simple ordinary abelian varieties of dimension $12$, each with endomorphism ring $\Z[\zeta_3]$. For $d=9$ it gives $64\,569\,960$ of dimension $36$. In either case each variety has two independent rational Tate classes modulo divisor products in its middle degree and none in smaller degrees. For fixed $d$ the common starting curve can be a smooth plane quartic over $\F_3(t)$, and the varieties and their integral cycle generators can be taken over one finite extension.

\paragraph{Checks and disclosure.}
The accompanying scripts test selected calculations. In genus three \texttt{anc/graphs.py} computes the graph operators modulo 1009. For $Q_8\times C_2$, using the two quaternion generators and the generator of $C_2$, the initial closure under the operation in Proposition~\ref{prop:jordan} has dimension 38 in this reduction. Adding the six slides and closing again gives the target 39. For three copies of the standard module of dimension four, \texttt{anc/exterior.py} obtains total ranks 84 for $\Sp_4$ at two, 32 for $\SL_4$ at two, and 35 for the full orthogonal group at three. The script \texttt{anc/pryms.py} enumerates the orbits in six small cases of \eqref{eq:number}, including the example giving $360$. These calculations are independent of the proofs.

The text was generated primarily with OpenAI Codex. AI agents reviewed the arguments and proposed corrections. No human verification or understanding of any part is claimed.

\end{document}